\documentclass[11pt,reqno]{amsart}

\usepackage{amssymb,amsmath,amsthm,amsfonts,amscd,bbm}
\usepackage{enumitem,mathtools,array,mathrsfs}
\usepackage{graphicx,xcolor,hyperref}
\usepackage{tikz,tikz-cd}
\usepackage{fullpage,booktabs}
\allowdisplaybreaks[2]
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\small arXiv:#1}}
\newcommand{\arXiv}[1]{\href{https://arxiv.org/abs/#1}{\small arXiv:#1}}
\newcommand{\doi}[1]{\href{https://dx.doi.org/#1}{{\small DOI:#1}}}

\newcommand{\mathscinet}[1]{\href{https://www.ams.org/mathscinet-getitem?mr=#1}{\small #1}}
\newcommand{\googlebooks}[1]{(preview at \href{https://books.google.com/books?id=#1}{google books})}

\newcommand{\numdam}[1]{}

\DeclareMathAlphabet{\mathpzc}{OT1}{pzc}{m}{it}

\def\semicolon{;}
\def\applytolist#1{
    \expandafter\def\csname multi#1\endcsname##1{
        \def\multiack{##1}\ifx\multiack\semicolon
            \def\next{\relax}
        \else
            \csname #1\endcsname{##1}
            \def\next{\csname multi#1\endcsname}
        \fi
        \next}
    \csname multi#1\endcsname}

\def\calc#1{\expandafter\def\csname c#1\endcsname{{\mathcal #1}}}
\applytolist{calc}QWERTYUIOPLKJHGFDSAZXCVBNM;
\def\bbc#1{\expandafter\def\csname bb#1\endcsname{{\mathbb #1}}}
\applytolist{bbc}QWERTYUIOPLKJHGFDSAZXCVBNM;
\def\bfc#1{\expandafter\def\csname bf#1\endcsname{{\mathbf #1}}}
\applytolist{bfc}QWERTYUIOPLKJHGFDSAZXCVBNM;
\def\sfc#1{\expandafter\def\csname s#1\endcsname{{\sf #1}}}
\applytolist{sfc}QWERTYUIOPLKJHGFDSAZXCVBNM;
\def\fc#1{\expandafter\def\csname f#1\endcsname{{\mathfrak #1}}}
\applytolist{fc}QWERTYUIOPLKJHGFDSAZXCVBNM;

\theoremstyle{definition}
\newtheorem{thm}{Theorem}[section]
\newtheorem*{thm*}{Theorem}
\newtheorem{thmalpha}{Theorem}

\newtheorem{criterion}{Criterion}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{coralpha}[thmalpha]{Corollary}
\newtheorem*{cor*}{Corollary}

\newtheorem*{conj*}{Conjecture}
\newtheorem{lem}[thm]{Lemma}
\newtheorem*{lem*}{Lemma}

\newtheorem{prop}[thm]{Proposition}

\newtheorem*{quest*}{Question}
\newtheorem*{claim*}{Claim}

\theoremstyle{definition}

\newtheorem*{defn*}{Definition}
\newtheorem*{nota*}{Notation}

\newtheorem{nota}[thm]{Notation}

\newtheorem{ex}[thm]{Example}
\newtheorem{sub-ex}[thm]{Sub-Example}
\newtheorem{counter-ex}[thm]{Counter-Example}
\newtheorem{rem}[thm]{Remark}
\newtheorem*{rem*}{Remark}

\definecolor{dark-red}{rgb}{0.7,0.25,0.25}
\definecolor{dark-blue}{rgb}{0.15,0.15,0.55}
\definecolor{medium-blue}{rgb}{0,0,.8}
\definecolor{DarkGreen}{RGB}{0,150,0}
\definecolor{rho}{named}{red}
\hypersetup{
   colorlinks, linkcolor={purple},
   citecolor={medium-blue}, urlcolor={medium-blue}
}
\hypersetup{pdftitle={Unitarizability of near-group categories},pdfauthor={Quan Chen}}

\newcommand{\id}{\operatorname{id}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\FPdim}{\operatorname{FPdim}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\one}{\mathbbm{1}}
\newcommand{\ip}[2]{\langle #1\mid #2\rangle}

\newcommand{\ad}{\mathrm{ad}}
\newcommand{\pt}{\mathrm{pt}}

\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Vect}{\mathsf{Vec}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Forg}{\operatorname{Forg}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Dim}{\operatorname{Dim}}
\begin{document}

\title[Unitarizability of near-group categories]{Unitarizability of near-group categories}
\author{Quan Chen}
\date{16 December 2026}
\begin{abstract}
Let $\cC$ be a complex near-group category of type $G+m$ and put $n=|G|$.
Every such category with $m<n$ is unitarizable.
For $m=n$ and for $(G,m)=(\bbZ/3\bbZ,6)$ we prove that unitarizability is equivalent to pseudo-unitarity.

For a pseudo-unitary category with $m=kn$, $k\geq1$, we exhibit a self-dual simple object $u$ in the adjoint subcategory of the Drinfeld center.
Its tensor square contains every noninvertible simple object of this subcategory.
We prove that $\cC$ is unitarizable exactly when the five-point vacuum block of $u$ has a single Hodge parity,
or equivalently when the six-strand braid representation on its vacuum block preserves a positive definite Hermitian form.
Both conditions detect constancy of the Hodge-graded fusion matrix of $u$ in the mirror normalization.

At $m=n$ an average of second Frobenius--Schur indicators forces the multiplicities needed for constancy.
For $\bbZ/3\bbZ+6$ we also use twist moments and modular column identities.
As an application we recover a phase identity for normalized finite quantum dilogarithms at the positive dimension root.
This gives a categorical proof of the cyclic unit-circle conjecture of He, Liu, Lu, Palcoux and Ren.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

A fusion category $\cC$ over $\bbC$ is a \emph{near-group category} if it has a unique noninvertible simple object $X$ up to isomorphism.
Let $G$ be the group of isomorphism classes of invertible objects and set $n=|G|$.
We use the same letter for an element of $G$ and a representative, and write $\overline{Y}$ for a rigid dual of $Y$.
Then $\overline{X}\cong X$ and for some $m\in\bbZ_{\geq0}$ the fusion rules are
\begin{equation}\label{eq:rules}
       g\otimes X\cong X\otimes g\cong X,\qquad
       X^{\otimes 2}\cong\bigoplus_{g\in G}g\oplus X^{\oplus m}.
\end{equation}
We say that $\cC$ has type $G+m$.
We use $Y^{\otimes r}$ for tensor powers and $Y^{\oplus r}$ for direct sums.

Does the \emph{given} category $\cC$ admit a unitary model?
The fusion rules determine the multiplicities in both decompositions of $X^{\otimes 3}$.
The associator identifies the two decompositions, and the existence of a unitary model for one choice of associator leaves the question open for another.
Write
\[
 d=\FPdim(X)=\frac{m+\sqrt{m^2+4n}}2,\qquad
 D=\FPdim(\cC)=n+d^2.
\]
We call $\cC$ \emph{unitarizable} if it is tensor equivalent to a unitary fusion category,
and \emph{pseudo-unitary} if its intrinsic global dimension $\Dim(\cC)$ equals $D$.
Unitarizability implies pseudo-unitarity \cite[\S8.4]{MR2183279}.
A pseudo-unitary category has a canonical spherical structure with positive dimensions \cite[Prop.~8.23]{MR2183279}.
Already the rule $X^{\otimes 2}\cong\one\oplus X$ admits two tensor equivalence classes \cite[Main Theorem]{MR1981895}.
The Yang--Lee category fails pseudo-unitarity \cite[\S8.4]{MR2183279}.
Whether every pseudo-unitary fusion category is unitarizable remains open \cite[Question~8.13 and the subsequent discussion]{2611.27972v2}.

\begin{thmalpha}\label{thm:main}
Let $\cC$ be a complex near-group category of type $G+m$ with $n=|G|$.
If $m<n$, then $\cC$ is unitarizable.
If $m=n$, then $\cC$ is unitarizable if and only if it is pseudo-unitary.
\end{thmalpha}

\begin{thmalpha}\label{thm:three}
For type $\bbZ/3\bbZ+6$, unitarizability is equivalent to pseudo-unitarity.
\end{thmalpha}

Together with known multiplicity bounds, these theorems settle the question through rank five (Corollary~\ref{cor:lowrank}).
The case $m<n$ follows from known structure theorems.
For $m=n$ and $\bbZ/3\bbZ+6$ we use a common criterion for all positive multiples of $n$.

Tambara and Yamagami classified the case $m=0$ \cite{MR1659954}.
Siehler studied the associators compatible with near-group fusion rules \cite{MR1997336}.
In the $C^*$ setting Evans and Gannon studied near-group categories and their doubles \cite{MR3167494},
and Izumi developed a classification method using endomorphisms of Cuntz algebras \cite{MR3635673}.
For $m>0$ the results of Nikshych and Ostrik \cite[Appendix]{MR3427429} give the reduction in Proposition~\ref{prop:small}.

At $m=n$ Radchenko and Wheeler construct near-group categories from finite quantum dilogarithms \cite{2609.21892}.
For cyclic groups He, Liu, Lu, Palcoux and Ren obtain pseudo-unitary categorifications by Galois conjugation \cite{2610.11652}.
Edie-Michell and Hill give a graph planar algebra construction for odd cyclic groups through order $13$ \cite{2609.26684}.
Theorem~\ref{thm:main} applies to every pseudo-unitary associator with $m=n$.
We study the center of the given category using the branching results of Schopieray, Wang and Yu \cite{2611.11240}.

\subsection{A finite criterion for positive multiples of the group order}\label{sub:main}
Let $U:\cZ(\cC)\to\cC$ forget the half-braiding.
An \emph{invertible lift} of $g\in G$ is an invertible object $Y$ of $\cZ(\cC)$ with $U(Y)\cong g$.
Write $\cP=\cZ(\cC)_{\pt}$ for the pointed subcategory and $\cD=\cZ(\cC)_{\ad}$ for the adjoint subcategory,
generated by the tensor products $z\otimes\overline{z}$ for simple objects $z$.

Suppose that $\cC$ is pseudo-unitary of type $G+kn$ with $k\geq1$.
Proposition~\ref{prop:branch} gives a unique simple object $u$ of $\cZ(\cC)$ satisfying
\[
                         U(u)\cong\one\oplus X^{\oplus k}.
\]
Uniqueness gives $\overline{u}\cong u$.
We prove that $u$ lies in $\cD$ and that $u^{\otimes 2}$ contains every noninvertible simple object of $\cD$ (Proposition~\ref{lem:generator}).
This holds even when some invertibles of $\cC$ have no invertible lift.

Write $\Irr(\cA)$ for a set of representatives of the simple objects of a fusion category $\cA$.
For simple objects of the full center put
\[
 \begin{gathered}
 V(x_1,\ldots,x_j)=\cZ(\cC)(\one\to x_1\otimes\cdots\otimes x_j),\\
 V_{xy}^z=\cZ(\cC)(z\to x\otimes y)\cong V(x,y,\overline{z}),\qquad
 V_j=\cZ(\cC)(\one\to u^{\otimes j}).
 \end{gathered}
\]
At a framed fusion tree these blocks carry Godfard's Hodge grading \cite{2406.07459,doi:10.1515/crelle-2026-0095}.
In weight zero, $V(p)$ denotes the part of \emph{degree} $p$, or type $(p,-p)$.
Sewing adds degrees.
Once the two-point lines have degree zero, shifting each simple object $x$ by $s(x)$ adds the sum of the shifts to a block, with $s(\overline{x})=-s(x)$.
These shifts leave $V_j$ unchanged since $u$ is self-dual, but shift $V_{uy}^z$ by $s(y)-s(z)$.
We therefore use Sun's mirror normalization, in which all three-point degrees are integral \cite[Lem.~2.1 and Thm.~3.3]{hexagon:2612.01718v1}.
For $y,z\in\Irr(\cD)$ and a formal variable $t$ define
\[
 \big(N_u^{\cD}(t)\big)_{zy}
   =\sum_{p\in\bbZ}\dim_{\bbC} V_{uy}^z(p)\,t^p .
\]
Column $y$ records multiplicities in $u\otimes y$ by degree.
At $t=1$ we recover the fusion matrix.

\begin{criterion}[Five points and six strands]\label{crit:finite}
Suppose that $\cC$ is pseudo-unitary of type $G+kn$, $k\geq1$.
With $u$ and $\cD$ as above, the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em,itemsep=1pt]
\item\label{it:unitary} $\cC$ is unitarizable.
\item\label{it:matrix} In the mirror normalization, $N_u^{\cD}(t)=N_u^{\cD}(1)$.
\item\label{it:zero} $V_5$ is concentrated in degree zero.
\item\label{it:parity} All Hodge degrees occurring in $V_5$ have the same parity.
\item\label{it:braid} The braid group on six strands preserves a positive definite Hermitian form on $V_6$.
\end{enumerate}
For $k=1$ all five conditions hold.
\end{criterion}

The equivalences are proved in \S\ref{sub:tests}.
For $k=1$ we prove the matrix equality in Proposition~\ref{prop:boundary}.
This gives the boundary case of Theorem~\ref{thm:main}.
For $k=2$ and $G=\bbZ/3\bbZ$ we verify the same equality in \S\ref{sec:three} and obtain Theorem~\ref{thm:three}.

To test \ref{it:braid} directly from the braiding, choose a basis of $V_6$ and let $B_i$ denote the matrix of the $i$-th adjacent crossing.
We ask whether the real vector space of Hermitian solutions of
\[
                B_i^\dagger G_6 B_i=G_6\qquad(1\leq i\leq5)
\]
meets the positive definite cone.
Here $\dagger$ is conjugate transpose in the chosen coordinates.
By rescaling we can equivalently require $G_6\succeq\id_{V_6}$ in these coordinates.
For instance, in the case $\bbZ/3\bbZ+6$ the fusion rules of \S\ref{sec:three} give
$\dim_{\bbC}V_6=4^2+57^2+60^2+6\cdot26^2=10{,}921$.

\subsection{Reduction and conventions}\label{sub:reduction}
We first explain why Criterion~\ref{crit:finite} addresses every remaining multiplicity.
In \cite[Appendix]{MR3427429}, Nikshych and Ostrik write $n$ for our $m$.

\begin{prop}\label{prop:small}
If $m<n$, then $\cC$ is unitarizable.
If $m\geq n$, then $d$ is irrational, $G$ is abelian and $m=kn$ for some integer $k\geq1$.
\end{prop}
\begin{proof}
Suppose first that $m>0$ and $d$ is irrational.
As in the opening of \cite[Appendix~A.2]{MR3427429}, use Thornton's theorem \cite[Thm.~1.3]{1102.4640} to choose an embedding giving a pseudo-unitary conjugate.
In the positive spherical structure the dimension of $X$ is then $d$.
Theorem~A.6 of that appendix implies that $G$ is abelian and $n$ divides $m$.
Both conclusions concern the unchanged fusion rules, so they hold for the original category.

If $0<m<n$, this divisibility is impossible.
Hence $d$ is rational, and the monic equation $d^2-md-n=0$ gives $d\in\bbZ$.
The original category is integral, hence weakly group-theoretical by \cite[Thm.~A.11]{MR3427429}.
For $m=0$ the invertibles and the additive span of $X$ give a faithful $\bbZ/2\bbZ$-grading with pointed neutral component,
again giving a weakly group-theoretical category.
In both cases \cite[Thm.~5.20]{MR3021796} gives a unitary model.

Finally $m\geq n$ implies $0<d-m=n/d<1$.
Thus $d$ is an irrational algebraic integer and the first paragraph applies.
\end{proof}

The intrinsic global dimension
\[
               \Dim(\cC)=\sum_{z\in\Irr(\cC)}|z|^2
\]
uses the categorical squared norms of the simple objects.
For each $z$ choose an isomorphism $j_z:z\to\overline{\overline{z}}$ and use it to take the two traces of $\id_z$.
Their product $|z|^2$ is independent of $j_z$, since rescaling $j_z$ rescales the traces by reciprocal factors.
This definition precedes any choice of pivotal structure \cite[\S2]{MR2183279}.
In a spherical category $|z|^2$ is the square of the spherical dimension.

\begin{nota}\label{nota:basic}
For objects $V,W$ and a simple object $z$ we use
\[
 [W:V]=\dim_{\bbC}\cC(V\to W),\qquad f_V=\FPdim(V),\qquad \nu_z=\nu_2(z).
\]
Thus $[W:z]$ is the multiplicity of $z$ in $W$, while for general $V$ we have
$[W:V]=\sum_{z\in\Irr(\cC)}[W:z][V:z]$.
In the Grothendieck group $K_0(\cC)$ we denote the class of $V$ by $[V]$.
We extend $[\,\cdot\, :z]$ linearly to formal sums of classes.

In a spherical category $\nu_j(V)$ denotes the $j$-th pivotal Frobenius--Schur indicator, additive in $V$.
It is the trace of the cyclic rotation of $\cC(\one\to V^{\otimes j})$.
In particular $\nu_1(V)=[V:\one]$.
For a simple object $z$ the second indicator vanishes if $z\ncong\overline{z}$.
Otherwise it is $1$ or $-1$ according as a nonzero self-duality form on $z$ is symmetric or skew under pivotal transposition.
We use these conventions in each category.
\end{nota}

A tensor functor is \emph{dominant} if every simple object of the target occurs as a direct summand of an object in its image.
We use both $U$ and its restriction $U_{\cD}=U|_{\cD}$.
Their right adjoints have different targets,
\[
 \begin{tikzcd}[column sep=4.5em]
 \cZ(\cC)\arrow[r,shift left=0.65ex,"U"] &
 \cC\arrow[l,shift left=0.65ex,"I"] \arrow[r,shift left=0.65ex,"J"]&
 \cD\arrow[l,shift left=0.65ex,"U_{\cD}"]
 \end{tikzcd}
 \qquad U\dashv I,\quad U_{\cD}\dashv J .
\]
The object $J(V)$ consists precisely of the summands of $I(V)$ in $\cD$, with their multiplicities.
Indeed $[J(V):z]=[V:U(z)]=[I(V):z]$ by adjunction for every simple $z$ in $\cD$.

\subsection{How Hodge degrees detect unitarity}
We first explain the role of the graded matrix in Criterion~\ref{crit:finite}.
Successive fusion with $u$ gives
\[
 \sum_{p\in\bbZ}\dim_{\bbC} V_j(p)t^p
        =\big(N_u^{\cD}(t)^j\big)_{\one,\one}.
\]
A constant matrix therefore places every $V_j$ in degree zero.
On each nonzero block a flat polarization is then definite up to sign, so the pure braid image has compact closure.
The criterion of Galindo, Rowell and Ruan \cite[Cor.~8.10(iii)]{2611.27972v2} unitarizes the braided fusion category generated by $u$.
Its forgetful functor to $\cC$ is dominant since $U(u)$ contains $X$.
Lemma~\ref{lem:descent} gives descent to $\cC$.
Conversely, a unitary model of $\cC$ gives the degree-zero grading on the center, which agrees with the mirror normalization.

How can a single block control all these powers?
Consider the four-point block for $x,y,\overline{y},\overline{x}$.
The nested cups start in degree zero.
After recoupling they give the identity of $x\otimes y$.
In a simple channel $z$, reflection pairs a vector of degree $p$ with its bilinear dual of the same degree.
Thus the identity has a nonzero component of degree $2p$ for every degree present in $V_{xy}^z$.

The dimensions of the degree spaces are constant along the path, but a transported vector can change degree.
If the degrees in each nonzero $V_{xy}^z$ have one parity, allowed to depend on $z$, the four-point block has only even degrees.
Griffiths transversality allows off-diagonal terms of the connection only between adjacent degrees.
The grading is therefore parallel, so $2p=0$ for every occurring $p$.

In $V_5$ we fuse the two outer pairs of $u$ to $a$ and $\overline{b}$.
For noninvertible $a,b$ the support of $u^{\otimes 2}$ lets us see $V_{au}^b$ inside $V_5$ up to a degree shift.
One parity in $V_5$ therefore suffices.
With a sixth strand the middle vertex becomes a varying four-point block for $a,u,u,\overline{a}$.
An invariant positive definite form restricts to a flat positive definite form on that block.
The determinant argument of Lemma~\ref{lem:flat} then makes its grading parallel.
In both arguments channels involving an invertible object are multiplicity-free.

At $k=1$ the calculation of \S\ref{sec:average} gives
\[
              \nu_2(J(X))=[J(X):J(X)]=n+2.
\]
Every noninvertible simple object of $\cD$ consequently occurs once in $J(X)$ and has second indicator $+1$.
A change of cut against one simple object restricting to $X$, followed by symmetry of the graded matrix, fixes the remaining columns.

\subsection{The case of \texorpdfstring{$\bbZ/3\bbZ+6$}{Z/3Z + 6}}
For pseudo-unitary near-group categories with $G=\bbZ/3\bbZ$, Larson's bound leaves $m=6$ as the only multiplicity exceeding $|G|$ \cite[Thm.~4.11]{MR3229513}.
Izumi classified the two $C^*$ near-group categories of this type \cite[Thm.~10.19]{MR3635673}.
Theorem~\ref{thm:three} shows that these models exhaust the pseudo-unitary categorifications.
The twists and moments for a known realization appear in \cite[Ex.~4.16]{2611.11240}.
We explain how to force the data we need for an arbitrary pseudo-unitary categorification.

Here $n=3$, $k=2$ and $W=J(X)$ satisfies
\[
                 [W:W]=14,\qquad \nu_2(W)=6+2\nu_2(X).
\]
For a simple summand $b$ with $U(b)\cong X^{\oplus\kappa_b}$, give its twist weight $\kappa_b^2$.
After complex conjugation if necessary, the first two twist moments force $\nu_2(X)=1$ and leave two twists $-1$ and $i$ of total weights $2$ and $4$.
The weight $4$ could still come from one object of multiplicity two.
A comparison of modular columns shows that the two objects $p,q$ of twist $-1$ are dual to one another.
Equality in the indicator bound then forces four self-dual objects of twist $i$, each restricting to $X$.
Graded associativity fixes the matrix of $p$, and the occurrence of $u$ in $p^{\otimes 2}$ gives the matrix equality in Criterion~\ref{crit:finite}.

\begin{cor}\label{cor:twoclasses}
Up to $\bbC$-linear tensor equivalence there are exactly two pseudo-unitary near-group categories of type $\bbZ/3\bbZ+6$.
They are complex conjugates.
\end{cor}
\begin{proof}
Izumi's two unitary equivalence classes are exchanged by complex conjugation \cite[Thm.~10.19]{MR3635673}.
Both yield pseudo-unitary categories, and Theorem~\ref{thm:three} implies that these exhaust the pseudo-unitary tensor equivalence classes.
If the underlying complex fusion categories were tensor equivalent, Reutter's uniqueness theorem \cite[Thm.~1]{MR4538281} would give a unitary monoidal equivalence between the two models.
This contradicts Izumi's classification.
\end{proof}

\begin{cor}\label{cor:lowrank}
A complex near-group category of rank at most five is unitarizable if and only if it is pseudo-unitary.
\end{cor}
\begin{proof}
The rank is $|G|+1$.
Under pseudo-unitarity the following bounds exhaust the possibilities for $|G|\leq4$.
The middle column lists the values allowed by each bound.
For the trivial group $m=0$ would make $X$ invertible.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Group $G$ & Allowed $m$ & Multiplicity bound\\
\midrule
Trivial & $1$ & Ostrik \cite[Main Theorem]{MR1981895}\\
$\bbZ/2\bbZ$ & $0,1,2$ & Schopieray \cite[Thm.~1.1]{MR4655273}\\
$\bbZ/3\bbZ$ & $0,2,3,6$ & Larson \cite[Thm.~4.11]{MR3229513}\\
$\bbZ/4\bbZ$ & $0,3,4$ & Meng and Yu \cite[Thm.~1.1]{2611.12191}\\
$(\bbZ/2\bbZ)^2$ & $0,4$ & Schopieray \cite[Thm.~1.1]{MR4655273}\\
\bottomrule
\end{tabular}
\end{center}
Theorem~\ref{thm:main} applies to every entry with $m\leq |G|$.
The only remaining entry is $\bbZ/3\bbZ+6$, covered by Theorem~\ref{thm:three}.
The converse holds for every fusion category.
\end{proof}

For $k>1$ outside the case of Theorem~\ref{thm:three}, we leave open whether every pseudo-unitary near-group category of type $G+kn$ satisfies the matrix condition.

\subsection{The arithmetic application}\label{sub:cyclic}
The arithmetic application starts with a statement about the original coordinates of a finite quantum dilogarithm.
Let $G$ be finite abelian of order $N>1$ and let $Q$ be a quadratic form with nondegenerate associated bicharacter.
Use the normalized data $(E,Q,s)$ of \S\ref{sec:arithmetic}, including the relation at zero for $2\leq N\leq4$.
Here $s^2=N$ and the sign of $s$ is transported with the presentation.
If $d_E=-s/E(0)>0$, Lemma~\ref{lem:phase} and Proposition~\ref{prop:RW} give
\[
       \overline{E(g)}=Q(g)E(-g)\quad(g\in G),\qquad
       |E(g)|=1\quad(g\ne0).
\]
A tensor equivalence with a unitary model can change the multiplicity basis.
We recover the first identity in the prescribed basis by comparing two projections related by the Hilbert adjoint.

We specialize this statement to the cyclic values below.
Write $\zeta_r=e^{2\pi i/r}$ and let $\Phi$ denote the continued modular quantum dilogarithm of Radchenko and Wheeler \cite[(1)]{2609.21892}.
For $n\geq2$, in the normalization of He, Liu, Lu, Palcoux and Ren \cite[Props.~6.4--6.5]{2610.11652}, set
\begin{equation}\label{eq:arithmeticdata}
 \begin{gathered}
  \Delta_n=n(n+4),\qquad
  \varepsilon_n=\frac{n+2+\sqrt{\Delta_n}}2,\qquad
  \gamma_n=\begin{pmatrix}n+2&-1\\1&0\end{pmatrix},\\
  E_n(0)=\sqrt{\varepsilon_n},\qquad
  E_n(j)=e^{\pi i(n-1)/12}
       \Phi_{\gamma_n,0,0}\left(\frac{j}{1-\varepsilon_n^{-1}}
                       \,\middle|\,\varepsilon_n\right)
       \quad(1\leq j<n),\\
  L_n=\bbQ\big(\zeta_{4n},E_n(j)\mid 0\leq j<n\big).
 \end{gathered}
\end{equation}
These values are algebraic, and $\sqrt{\Delta_n}=2E_n(0)^2-(n+2)\in L_n$.
Thus conjugating this square root is equivalent to inverting $\varepsilon_n$.

\begin{coralpha}\label{cor:cyclic}
Let $n\geq2$ and use the field and values in \eqref{eq:arithmeticdata}.
For every embedding $\iota:L_n\hookrightarrow\bbC$ with $\iota(\sqrt{\Delta_n})=-\sqrt{\Delta_n}$,
\[
                       |\iota(E_n(j))|=1\qquad(1\leq j<n).
\]
\end{coralpha}

This is Conjecture~6.8 of \cite{2610.11652}, where Proposition~6.9 treats $n\leq6$.
For the arithmetic family the modulus assertion also follows from \cite[\S9.2, Prop.~7]{StarkReciprocity2026},
by extending the embedding to an automorphism of $\overline{\bbQ}$.
The categorical argument applies to arbitrary normalized data at the positive dimension root and determines the phase in the original presentation.
This addresses the phase issue raised after \cite[Prop.~VI.52]{2611.01524}.
It uses no form of the Stark conjecture.

\section{The tensor square of the generator in the center}\label{sec:lifts}

Proposition~\ref{prop:small} settles the case $m<n$ of Theorem~\ref{thm:main}.
For the remaining multiplicities we construct the simple object $u$ of Criterion~\ref{crit:finite}.
We show that $u^{\otimes 2}$ contains every noninvertible simple object of $\cD$.
This will let us recover all columns of $N_u^{\cD}(t)$ from a single block.

When $n=1$, the choice $m=0$ would make $X$ invertible.
The only remaining possibility is $m=1$ by the rank-two classification \cite[Main Theorem]{MR1981895}.
For the rest of this section and throughout \S\S\ref{sec:hodge}--\ref{sec:three}, take $m=kn$ with $k\geq1$ and assume $\cC$ is pseudo-unitary.
We write $G$ additively with identity $0$ and use the positive spherical structure.

\subsection{Restriction and induction}\label{sub:res}
We isolate two facts about adjoints so we can apply them to three different induction functors.

\begin{lem}\label{lem:ratio}
Let $F:\cA\to\cB$ be a tensor functor of fusion categories with right adjoint $R_F$.
For $Y\in\cA$ and $V\in\cB$ there are natural isomorphisms
\begin{equation}\label{eq:projection}
 \begin{aligned}
 R_F(V)\otimes Y&\cong R_F(V\otimes F(Y)),\\
 Y\otimes R_F(V)&\cong R_F(F(Y)\otimes V).
 \end{aligned}
\end{equation}
If $F$ is dominant, then
\begin{equation}\label{eq:ratio}
     f_{R_F(V)}=\frac{\FPdim(\cA)}{\FPdim(\cB)}f_V .
\end{equation}
\end{lem}
\begin{proof}
For the first isomorphism take the dual $\overline{Y}$ with evaluation $Y\otimes\overline{Y}\to\one$ and coevaluation $\one\to\overline{Y}\otimes Y$.
The tensor functor $F$ carries these maps to duality maps for $F(Y)$.
For $Z\in\cA$, rigidity and adjunction give
\[
\begin{aligned}
 \cA(Z\to R_F(V)\otimes Y)
 &\cong\cA(Z\otimes\overline{Y}\to R_F(V))\\
 &\cong\cB(F(Z)\otimes F(\overline{Y})\to V)\\
 &\cong\cB(F(Z)\to V\otimes F(Y)).
\end{aligned}
\]
Applying adjunction once more and using naturality in $Z$ gives the first formula.
For the second formula use the opposite dual, with evaluation $\overline{Y}\otimes Y\to\one$, to move $Y$ across the left side.
Here we use the same notation for the two choices of dual, which are isomorphic in a fusion category.

For the dimension assertion consider the regular class
$\sum_z f_z[z]$ in $\bbR\otimes_{\bbZ}K_0(\cA)$.
It is a common eigenvector for left tensor multiplication, with eigenvalues given by Frobenius--Perron dimensions.
The image of the direct sum of the simple representatives of $\cA$ contains every simple object of $\cB$ by dominance.
Its fusion matrix is strictly positive by rigidity.
Both the image of the regular class and the regular class of $\cB$ are positive eigenvectors of this matrix.
They are proportional, and applying $\FPdim$ gives their ratio.
The coefficient at a simple $V$ in the first vector is $\sum_z f_z[F(z):V]=f_{R_F(V)}$ by adjunction.
This proves \eqref{eq:ratio} by additivity.
\end{proof}

The pointed subcategory $\cC_{\pt}$ is tensor equivalent to $\Vect_G$, the category of $G$-graded vector spaces with the ordinary associator.
Indeed it acts on the additive span of $X$, which is equivalent to $\Vect$.
The action gives a tensor functor to endofunctors of $\Vect$ and hence to $\Vect$.
The scalar tensor constraints on its one-dimensional images trivialize the associator cocycle.

Write $\cR=\cZ_{\cC_{\pt}}(\cC)$ for the relative center.
An object $(V,b)$ of $\cR$ has natural isomorphisms $b_Y:Y\otimes V\to V\otimes Y$ for $Y\in\cC_{\pt}$ satisfying the half-braiding identity.
The two tensor functors
\[
\begin{aligned}
 \Res:\cZ(\cC)&\longrightarrow\cR,& (V,c)&\longmapsto(V,c|_{\cC_{\pt}}),\\
 \Forg:\cR&\longrightarrow\cC,& (V,b)&\longmapsto V
\end{aligned}
\]
satisfy $U=\Forg\circ\Res$.
Here $\Forg$ forgets the relative half-braiding.
Thus $U$ forgets a full half-braiding in two steps, first restricting it to the pointed subcategory and then forgetting the remaining crossings.
Let $\cE$ be the full replete subcategory of summands of $\Res(z)$ for $z\in\cD$.
Closure under tensor products, finite direct sums and duals makes $\cE$ a fusion category.

We restrict $\Res$ to $\cD$ with codomain $\cE$, and $\Forg$ to $\cE$ with codomain $\cC$.
Thus
\[
\begin{tikzcd}[column sep=4em,row sep=1.7em]
\cD \arrow[r,"\Res_{\cD}"] \arrow[d,hook]&\cE\arrow[r,"\Forg_{\cE}"]\arrow[d,hook]&\cC\arrow[d,equal]\\
\cZ(\cC)\arrow[r,"\Res"']&\cR\arrow[r,"\Forg"']&\cC
\end{tikzcd}
\qquad
 U_{\cD}=\Forg_{\cE}\circ\Res_{\cD}.
\]
Denote the right adjoints by
\[
 \Res\dashv\Ind,\qquad \Forg\dashv\Forg^R,\qquad
 \Res_{\cD}\dashv\Res_{\cD}^R,\qquad \Forg_{\cE}\dashv\Forg_{\cE}^R .
\]
In particular $I\cong\Ind\circ\Forg^R$, while $J\cong\Res_{\cD}^R\circ\Forg_{\cE}^R$.
The functor $\Res_{\cD}^R$ takes the part of $\Ind$ supported in $\cD$, by fullness and adjunction.

\subsection{The relative unit and the branching list}\label{sub:branching}
We give the details of the specialization of Schopieray, Wang and Yu
\cite[\S2.2, Props.~2.1 and 3.1]{2611.11240} that we need.
The relative center can be viewed as the category of objects equivariant under conjugation by the invertibles.
The right adjoint to $\Forg$ satisfies
\[
 \Forg(\Forg^R(V))\cong\bigoplus_{g\in G}g\otimes V\otimes\overline{g} .
\]
Indeed conjugation permutes the displayed translates, with the coherence maps coming from the associator.
For an equivariant source, the component at $0$ determines an equivariant map into this direct sum, and every map to $V$ extends by translation.
The unit translate shows dominance.
Thus \eqref{eq:ratio} gives $\FPdim(\cR)=nD$.

We recall the algebra description of the relative center from \cite[\S2.2]{2611.11240}.
The functor $\Res$ is dominant and
\[
       A_0=\Ind(\one_{\cR})\in\cZ(\cC),\qquad
       \alpha=f_{A_0}=\frac{D^2}{nD}=2+kd .
\]
Here the center has dimension $D^2$ and we have used $d^2=n+knd$.
The multiplication $A_0\otimes A_0\to A_0$ is adjoint to the tensor product of two counits $\Res(A_0)\to\one_{\cR}$, followed by the unit identification.
Its unit is adjoint to $\id_{\one_{\cR}}$.
This makes $A_0$ a connected \'etale algebra, that is, a commutative separable algebra containing the tensor unit once.
Under the tensor equivalence between $\cR$ and $\cZ(\cC)_{A_0}$, restriction takes $z$ to the free right module $z\otimes A_0$ and $\Ind$ forgets its module action.

A right module with action $r_M:M\otimes A_0\to M$ is \emph{local} if
$r_M c_{A_0,M}c_{M,A_0}=r_M$, where $c$ denotes the braiding in the center.
The local modules correspond to $\cZ(\cC_{\pt})$ inside $\cR$.
Their unit is the regular module, whose underlying object in the full center is $A_0$.
Each relative crossing preserves the pointed part of the underlying object and its direct sum of copies of $X$ separately, because these have no common simple object after tensoring on either side by an invertible.
Consequently the relative simples with pointed image are exactly the local simples.
They are invertible and indexed by $(g,\chi)$ with $g\in G$ and $\chi\in\widehat G$, the character group of $G$.
All other relative simples forget to positive direct sums of $X$.

For each simple object $z$ of the full center set
\[
       h_z=\sum_{g\in G}[U(z):g],\qquad
       \kappa_z=[U(z):X],\qquad f_z=h_z+\kappa_zd .
\]
The functor $U$ preserves the spherical dimensions.
The information that we need is the pointed part together with $\kappa_z$.

\begin{prop}\label{prop:branch}
For each $g\in G$ exactly two simple objects $Y_g,Y'_g$ have pointed part equal to $g$.
Order them so that
\[
 U(Y_g)\cong g\oplus X^{\oplus\ell_g},\qquad
 U(Y'_g)\cong g\oplus X^{\oplus(k-\ell_g)},\qquad
 0\leq\ell_g\leq k/2 ,
\]
choosing either order in case of equality.
Each unordered pair of distinct elements $g,f$ gives exactly one simple object with image
$g\oplus f\oplus X^{\oplus k}$.
Every remaining simple object has zero pointed part.
Moreover
\[
       Y_0=\one,\qquad u=Y'_0,\qquad
       A_0\cong\one\oplus u,\qquad h=f_u=1+kd,\qquad d^2=nh .
\]
\end{prop}
\begin{proof}
For fixed $g$, adjunction shows that $\Forg^R(g)$ is the direct sum of the $n$ relative lifts of $g$, each once.
Inducing them separately gives $n$ nonzero pieces of $I(g)$.
By \eqref{eq:ratio} each piece has dimension $\alpha=2+kd$.
Since $d$ is irrational, each piece has precisely two pointed terms counted with multiplicity and $k$ copies of $X$ after forgetting.

On the other hand the formula for full induction \cite[\S2.1 and (10)]{2611.11240} gives
\begin{equation}\label{eq:full}
 \begin{aligned}
 U(I(g))&\cong\bigoplus_{y\in\Irr(\cC)}y\otimes g\otimes\overline{y}\\
        &\cong g^{\oplus n}\oplus\bigoplus_{f\in G} f\oplus X^{\oplus kn}.
 \end{aligned}
\end{equation}
The term indexed by $X$ contributes $X^{\otimes 2}$.
Every simple summand $z$ of $I(g)$ contains $g$ after forgetting, by $[I(g):z]=[U(z):g]$.
For $f\ne g$ the unique occurrence of $f$ therefore belongs to a piece with pointed terms $g,f$.
That piece must already be simple, since a second constituent would require a second copy of $g$ in it.
The same object occurs in $I(f)$ by adjunction, so the pair is unordered.

Each of the $n-1$ simple pieces just identified has one copy of $g$ after forgetting.
By adjunction it occurs exactly once in $I(g)$.
The last piece therefore shares no constituent with these pieces and has pointed part $g^{\oplus 2}$.
Since $[I(g):I(g)]=[U(I(g)):g]=n+1$ by \eqref{eq:full}, the residual sum of squared multiplicities is $(n+1)-(n-1)=2$.
Thus the piece splits into two distinct simple objects, each with one copy of $g$.
The remaining copies of $X$ divide between them as asserted.
At $g=0$ the piece containing $\one$ is $\Ind(\one_{\cR})$ by adjunction.
This gives $A_0$ and $u$.
\end{proof}

The object $u$ is self-dual by its restriction.
The only simple objects with $\kappa_z=0$ are invertible.
The map on invertible classes induced by $U$ is injective because $k>0$.
Write
\[
   K=U(\Irr(\cP))=\{g\in G:\ell_g=0\}\leq G,\qquad r=[G:K].
\]
We identify the image with a subgroup of $G$.
Duality sends the unordered pair $Y_g,Y'_g$ to the pair at $-g$, so $\ell_{-g}=\ell_g$.

\subsection{A row of the modular matrix}\label{sub:row}
We use the twist $\theta$ from the positive spherical structure and the braiding, with
$\theta_{x\otimes y}=c_{y,x}c_{x,y}(\theta_x\otimes\theta_y)$.
On a simple object we use the same symbol for its twist scalar.
The twists have finite order, and we use the unnormalized matrix
\begin{equation}\label{eq:balancing}
 S_{xy}=\tr(c_{y,x}c_{x,y}),\qquad
 \theta_x\theta_y S_{xy}=\sum_z[x\otimes y:z]f_z\theta_z
\end{equation}
for simple $x,y$.
Thus $S_{\one,z}=f_z$.
The center is modular by \cite[Cor.~8.20.14]{MR3242743}, and $S/D$ is unitary by \cite[Thm.~8.17.4(iii)]{MR3242743}.
We use the centralizer identities of \cite[Thm.~8.21.1(i) and Cor.~8.22.8]{MR3242743}.
In the full center $\cD=\cP'$ consists of the objects whose double braiding with every object of $\cP$ is trivial, and
\[
        \FPdim(\cD)\FPdim(\cP)=D^2,\qquad \FPdim(\cP)=|K|.
\]

For later use, recall both indicator formulas of Ng and Schauenburg \cite[Thms.~4.1 and 7.5]{MR2313527}.
For $V$ simple in $\cC$ and $z$ simple in $\cZ(\cC)$ they give
\begin{equation}\label{eq:indicators}
 \begin{aligned}
 \nu_j(V)&=\frac1D\sum_i [U(i):V]f_i\theta_i^j,\\
 \nu_z&=\frac1{D^2}\sum_{i,l}[i\otimes l:z]f_if_l\theta_i^2\theta_l^{-2}.
 \end{aligned}
\end{equation}
The indices $i,l$ run over the simple representatives of the center.
The two denominators are the dimensions of the respective categories in which the indicators are taken.
For $V=\one$ and $j=1$ the first formula gives
\[
 \sum_i[I(\one):i] f_i\theta_i=D=f_{I(\one)}=\sum_i[I(\one):i] f_i .
\]
Equality in the triangle inequality forces every constituent of $I(\one)$ to have twist one.
In particular $\theta_{A_0}=\id_{A_0}$ and $\theta_u=1$.

We recall the branching formula in the normalization used here.
Let $A$ be a connected \'etale algebra of trivial twist and positive dimension in a positive spherical modular category.
Let $F_A$ forget the action on a local right $A$-module, and write $S^{\mathrm{loc}}$ for the unnormalized modular matrix of the local modules.
For a simple local module $\xi$ and a simple ambient object $z$, \cite[Thm.~3.2, (12)]{2611.11240} gives
\begin{equation}\label{eq:localbranch}
 S_{F_A(\xi),z}
       = f_A\sum_{\eta\ \mathrm{local\ simple}}[F_A(\eta):z]\,S^{\mathrm{loc}}_{\xi,\eta}.
\end{equation}
We extend $S$ additively in each variable and use the same double braiding convention on both sides.
Changing the convention dualizes the first index of both matrices.
At the local unit $\xi=A$, the entry $S^{\mathrm{loc}}_{\xi,\eta}$ is the dimension of $\eta$ in the local category.
The ambient dimension of $F_A(\eta)$ is $f_A$ times this dimension.

\begin{lem}\label{lem:unitrow}
For every simple object $z$ of $\cZ(\cC)$ one has
\begin{equation}\label{eq:Srow}
        S_{A_0,z}=\alpha h_z,\qquad
        S_{I(\one),z}=D[U(z):\one].
\end{equation}
In particular $u\in\cD$.
\end{lem}
\begin{proof}
First apply \eqref{eq:localbranch} to $A_0$ with $\xi$ the local unit.
The forgetful functor on local modules is the restriction of $\Ind$.
Each local simple object is invertible, so each entry in the local unit row is one.
Hence
\[
 S_{A_0,z}
 =\alpha\sum_{\xi\ \mathrm{local\ simple}}[\Ind(\xi):z]
 =\alpha\sum_{\xi\ \mathrm{local\ simple}}[\Res(z):\xi]
 =\alpha h_z .
\]
For the second identity take the trivial fusion subcategory $\Vect$ in place of $\cC_{\pt}$.
Now restriction is $U$, the algebra is $I(\one)$, and $\cZ(\Vect)$ has just one simple object.
The single local simple object is the unit and again its local dimension is one.
Now \eqref{eq:localbranch} gives $S_{I(\one),z}=D[I(\one):z]=D[U(z):\one]$.

For an invertible lift $Y$, the first identity gives $S_{u,Y}=\alpha-1=f_u$.
The double braiding is scalar on the simple object $u\otimes Y$, so its trace implies that this scalar is one.
This holds for every $Y$, proving $u\in\cP'$.
\end{proof}

\subsection{The support problem}
We now show how much of $\cD$ is visible in $u^{\otimes 2}$.
The question is delicate when $K$ is proper.
We will record multiplicities in $\cE$ before applying $\Forg_{\cE}$.

\begin{lem}\label{lem:relative}
Let $\mathcal I=\Irr(\cE)\setminus\Irr(\cE_{\pt})$.
Then $\FPdim(\cE)=rD$, and for $i\in\mathcal I$ one has
\[
  \Forg_{\cE}(i)\cong X^{\oplus b_i},\qquad b_i\geq1,\qquad
                   \sum_{i\in\mathcal I} b_i^2=r .
\]
\end{lem}
\begin{proof}
By Lemma~\ref{lem:unitrow} both summands of $A_0$ are in $\cD$.
Thus $\Res_{\cD}^R(\one_{\cE})\cong A_0$.
Since $\Res_{\cD}$ is dominant by construction, \eqref{eq:ratio} gives
\[
   \FPdim(\cE)=\frac{\FPdim(\cD)}{f_{A_0}}
              =\frac{D^2}{|K|\alpha}=rD.
\]
The description of relative simples in \S\ref{sub:branching} gives the asserted form of $\Forg_{\cE}(i)$.
If $s$ is the number of invertibles in $\cE$, then
\[
              s+d^2\sum_i b_i^2=r(n+d^2).
\]
Since $d^2=n+knd$ is irrational, the constant and $d^2$ coefficients agree separately.
\end{proof}

On $\bbR^{\mathcal I}$ use the Euclidean dot product.
Define $b=(b_i)$ and
\[
 (w_z)_i=[\Res_{\cD}(z):i],\quad z\in\Irr(\cD),\qquad v=w_u .
\]
The unique unit summand in $\Res_{\cD}(u)$, given by adjunction, accounts for the entire pointed part of $U(u)$.
Thus
\[
       \Res_{\cD}(u)\cong\one_{\cE}\oplus V',
       \qquad V'=\bigoplus_{i\in\mathcal I}i^{\oplus v_i}.
\]
Apply \eqref{eq:projection} to $\Res_{\cD}$.
The induction of the left side is $A_0\otimes u$ and that of the unit is $A_0$.
Cancelling $u$ gives $u^{\otimes 2}\cong\one\oplus\Res_{\cD}^R(V')$.
Consequently
\begin{equation}\label{eq:vectors}
 \begin{aligned}
 [u^{\otimes 2}:z]-\delta_{z,\one}
   &=[\Res_{\cD}(z):V']=v\cdot w_z,&
 \kappa_z&=b\cdot w_z,\\
 [u^{\otimes 2}:u]&=\|v\|^2,& b\cdot v&=k.
 \end{aligned}
\end{equation}
Every noninvertible $z$ has $\kappa_z>0$, so $w_z$ has some positive coordinate.
It suffices to show that \emph{every} coordinate of $v$ is positive.
The projection of $v$ onto $\bbR b$ is $(k/r)b$.
If $v_i=0$, the $i$ coordinate alone contributes $(kb_i/r)^2\geq(k/r)^2$ to the squared distance from this line.
We will show that the squared distance is strictly smaller.

\subsection{A Verlinde coefficient and the distance estimate}\label{sub:verlinde}
For a fusion category $\cA$ let $e_y$ denote the coordinate vector at a simple representative $y$.
Our convention for ordinary multiplication matrices is
\[
        N_x^{\cA}e_y=\sum_z[x\otimes y:z]e_z .
\]
If $\cA$ is modular with positive dimensions, the Verlinde formula \cite[Cor.~8.14.4]{MR3242743} gives in this convention
\begin{equation}\label{eq:columns}
     N_x^{\cA}\overline{S^{\cA}_{\bullet j}}
       =\frac{S^{\cA}_{xj}}{f_j}\overline{S^{\cA}_{\bullet j}} .
\end{equation}
Indeed $S^{\cA}_{xj}/f_j$ defines a character of the fusion ring as a function of $x$.
This makes the $j$-th column a left eigenvector after transposition.
Using $(N_x^{\cA})^{\mathsf T}=N_{\overline{x}}^{\cA}$ and conjugating gives \eqref{eq:columns}.
We first use it in the full center, with $S^{\cZ(\cC)}=S$.

\begin{prop}\label{prop:lifts}
For each $g\in G$ put
\[
        Q_g=\frac{(k-2\ell_g)^2}{1+n\ell_g(k-\ell_g)} .
\]
Then $Q_g$ is a nonnegative integer and
\begin{equation}\label{eq:lifts}
 [u^{\otimes 2}:u]=\frac1n\sum_{g\in G}Q_g,\qquad
 \left\|v-\frac{k}{r}b\right\|^2=\frac1n\sum_{g\notin K}Q_g .
\end{equation}
\end{prop}
\begin{proof}
Put $a=\ell_g$, $c=k-a$, $f=1+ad$ and $f'=1+cd$.
Then $ff'=h(1+nac)$ and $\alpha^2=h(4+nk^2)$, so
\[
             \frac{\alpha}{f}+\frac{\alpha}{f'}=4+nQ_g .
\]
By \eqref{eq:Srow} and \eqref{eq:columns} the summands are the eigenvalues of $N_{A_0}^{\cZ(\cC)}$ at $Y_g,Y'_g$.
Their sum is rational and hence integral.
The denominator $1+nac$ is coprime to $n$, giving $Q_g\in\bbZ$.

The coefficient of $\one$ in $A_0^{\otimes 3}$ is $4+[u^{\otimes 2}:u]$ by self-duality of $u$.
In the cubic Verlinde sum the two simple objects at $g$ together contribute $\alpha^2(4+nQ_g)$ before division by $D^2$.
Each unordered pair contributes $(2\alpha)^3/\alpha=8\alpha^2$ and there are $n(n-1)/2$ such pairs.
The remaining entries vanish.
Thus
\[
 \begin{aligned}
 4+[u^{\otimes 2}:u]&=\frac1{D^2}\sum_z\frac{S_{A_0,z}^3}{f_z}\\
   &=\frac1{n^2}\left(\sum_{g\in G}(4+nQ_g)+4n(n-1)\right).
 \end{aligned}
\]
This proves the first formula.
Since $\|b\|^2=r$ and $b\cdot v=k$, the orthogonal projection of $v$ onto the line through $b$ has squared length $k^2/r$.
This is exactly the contribution of $K$ to the average, since $Q_g=k^2$ for $g\in K$.
Subtracting it proves the second formula.
\end{proof}

\begin{prop}\label{lem:generator}
Every noninvertible simple of $\cD$ occurs in $u^{\otimes 2}$.
Consequently $u$ generates $\cD$ and $U_{\cD}:\cD\to\cC$ is dominant.
\end{prop}
\begin{proof}
If $g\notin K$, then $k\geq2$ and $\ell_g(k-\ell_g)\geq k-1$, so
\[
             Q_g\leq\frac{(k-2)^2}{1+n(k-1)}<\frac{k}{n}.
\]
For $k<n$, integrality forces every such term to vanish.
For $k\geq n$, the squared distance in \eqref{eq:lifts} is strictly less than $k/n\leq(k/r)^2$, since $r\leq n$.
In both cases a zero coordinate $v_i$ would contribute $(kb_i/r)^2\geq(k/r)^2$ to this squared distance.
Thus every $v_i$ is positive.
For a noninvertible simple $z$ of $\cD$ the branching list gives $[U(z):X]>0$.
Hence $w_z\ne0$ and $[u^{\otimes 2}:z]=v\cdot w_z>0$ by \eqref{eq:vectors}.

For an invertible $y$ of $\cD$, the noninvertible simple object $y\otimes u$ occurs in $u^{\otimes 2}$.
Thus $y$ occurs in $(y\otimes u)\otimes u$ and hence in $u^{\otimes 3}$.
Finally $U(u)$ contains $X$ and $X^{\otimes 2}$ contains every simple of $\cC$, proving dominance.
\end{proof}

\begin{cor}\label{cor:secondpower}
If $k\leq n+2$ or $K=G$, then $r\mid k^2$ and
\[
             [u^{\otimes 2}:z]-\delta_{z,\one}=\frac{k}{r}[U(z):X]\qquad(z\in\Irr(\cD)).
\]
\end{cor}
\begin{proof}
For $2\leq k\leq n+2$ the bound on $Q_g$ for $g\notin K$ is strictly less than one since $(k-2)^2\leq n(k-2)$.
For $k=1$ every element lifts.
In all cases \eqref{eq:lifts} gives $v=(k/r)b$ and $[u^{\otimes 2}:u]=k^2/r$.
Apply \eqref{eq:vectors}.
\end{proof}

\begin{rem}
The order-three application of Corollary~\ref{cor:secondpower} will be used in \S\ref{sec:three}.
For a further example take $\bbZ/5\bbZ+40$.
If $K$ were trivial then $Q_0=64$.
For $\ell_g=1,2,3,4$ the possible values of $Q_g$ are $1,16/61,4/76,0$, respectively.
Only $1$ and $0$ are integral.
Since $\ell_{-g}=\ell_g$, the four remaining terms occur in equal pairs.
The numerator of the average in \eqref{eq:lifts} would be $64,66$ or $68$, none divisible by five.
Thus every invertible lifts in this example.
For comparison, Palcoux states this lifting result in \cite[Thm.~18.1]{hexagon:2611.01078v3} and gives a unitary realization in \cite[Thm.~23.1]{hexagon:2611.01078v3}.
The latter is an existence statement for one associator.
The preprint reports that human verification is incomplete.
The calculation above proves lifting independently for any pseudo-unitary category of this type.
\end{rem}

\section{Hodge degrees and unitarizability}\label{sec:hodge}

We prove the equivalences in Criterion~\ref{crit:finite}.
The geometric input is a four-point calculation.
It converts parallelism of a grading into vanishing of the degrees of the three-point spaces in a given tensor product.
Proposition~\ref{prop:matrix} relates such vanishing for all products with $u$ to unitarizability.
The support of $u^{\otimes 2}$ enters when we recover these products from five points or six strands.
Throughout we take $k\geq1$.

\subsection{From fusion trees to a variation of Hodge structure}
Let $\bbV(x_1,\ldots,x_j)$ denote the local system of blocks with the simple objects $x_i$ at the marked points.
Its fiber at the chosen framed tree is $V(x_1,\ldots,x_j)$.
The tree gives an order in which to apply the decomposition into simple objects.
A different tree gives a different presentation of a fiber, and a path of marked spheres gives a transport map.
Transport around a loop acts by a pure braid, with twists accounting for changes of the frames at the markings.
We use the modular functor of the full center even for objects in $\cD$, where the braiding can be degenerate.

On a four-point sphere the cross-ratio is a parameter.
As it approaches a boundary value the sphere splits into two three-point spheres meeting at a node.
Sewing expresses the limiting fiber as a direct sum over simple representatives at the node.
Each summand uses a simple object on one branch and its dual on the other.
For $x,y,z,\overline{w}$ the two ends of the real recoupling interval give
\begin{equation}\label{eq:recouple}
   \bigoplus_a V_{xy}^a\otimes V_{az}^w
      \ \xrightarrow{\ \text{transport}\ }\
   \bigoplus_b V_{yz}^b\otimes V_{xb}^w.
\end{equation}
Here $V_{xy}^a\cong V(x,y,\overline{a})$ by rigidity.
The arrow is the associator in fusion bases.
It is a parallel transport map and may mix degrees.
For more points we can perform the same operation in a subtree with the other vertices fixed.

We use Godfard's compactified moduli of framed spheres \cite[\S2.4, especially Def.~2.30]{2406.07459}.
Taking roots along the boundary accounts for finite local monodromy about the nodes, and finite stabilizers record the frame rotations.
In a local orbifold chart the variation extends smoothly to the boundary.
In particular the four-point base is a compact orbifold curve.
Along a boundary stratum sewing identifies local systems, so the formula also applies when one component varies and all others stay fixed.

Godfard's semisimplicity theorem \cite[Thm.~1.1]{doi:10.1515/crelle-2026-0095} and existence and uniqueness theorem \cite[Thm.~3.19]{2406.07459}
give compatible polarizable variations of Hodge structure on these blocks, unique up to shifts assigned to the simple objects.
We use weight zero.
The smooth subbundle $E_p$ of type $(p,-p)$ has fiber $V(p)$, and
\[
                 V=\bigoplus_{p\in\bbQ}V(p)
\]
has finite support.
The dimensions $\dim_{\bbC}V(p)$ are locally constant.
The subbundles $E_p$ need not be flat.

Fix a polarization $h$ on a block.
It is a flat Hermitian form making distinct types orthogonal.
On each nonzero $E_p$ the form is definite of sign $\epsilon_p\in\{1,-1\}$.
For any $r\in\bbZ$ with $E_p$ and $E_{p+r}$ nonzero one has
\[
                   \epsilon_{p+r}=(-1)^r\epsilon_p
\]
even if intervening types vanish \cite[Def.~3.1]{2406.07459}.
The positive Hodge metric $g$ is given on $E_p$ by $g=\epsilon_p h$, with distinct types orthogonal.
It need not be flat.
The sewing maps identify graded spaces, and we require no factorization of $h$ under these identifications.

The flat connection $\nabla$ defines the transport in \eqref{eq:recouple}.
For a smooth local section $s$ of $E_p$, Griffiths transversality gives
\begin{equation*}\tag{GT}\label{eq:transversality}
 \begin{aligned}
 \nabla^{1,0}s&\in\Gamma((E_p\oplus E_{p-1})\otimes\Omega^{1,0}),\\
 \nabla^{0,1}s&\in\Gamma((E_p\oplus E_{p+1})\otimes\Omega^{0,1}).
 \end{aligned}
\end{equation*}
Here $\Omega^{a,b}$ denotes forms of type $(a,b)$.
For each residue class $c\in\bbQ/\bbZ$, both parts of the connection preserve $\bigoplus_{p\in c} E_p$.
Transport therefore preserves degree modulo $\bbZ$ \cite[Rem.~3.2]{2406.07459}.
If no two occurring degrees differ by one, each $E_p$ is preserved separately.
We then call the grading \emph{parallel}.
The separate types in \eqref{eq:transversality} will be needed for Lemma~\ref{lem:flat}.

\subsection{Reflection of the Hodge grading}\label{sub:reflection}
The initial grading is unique up to shifts $s(x)$ assigned to simple objects $x$.
On the block for $x_1,\ldots,x_j$ such a shift adds $\sum_i s(x_i)$ to every degree.
If the two-point line of $x,\overline{x}$ has degree $q_x=q_{\overline{x}}$, shift each occurrence of $x$ by $-q_x/2$
\cite[Def.~3.15 and Prop.~3.18]{2406.07459}.
The two-point lines now have degree zero.
Sewing adds degrees, permutations preserve them, and the remaining shifts satisfy $s(\overline{x})=-s(x)$.
In particular they leave every $V_j$ unchanged since $\overline{u}\cong u$.

We choose these last shifts by Sun's mirror normalization \cite[Lem.~2.1]{hexagon:2612.01718v1}.
For $f\in V_{xy}^z$ let $\overline{f}:\overline{y}\otimes\overline{x}\to\overline{z}$ be its rigid dual, which depends $\bbC$-linearly on $f$.
For $g\in V_{\overline{y}\overline{x}}^{\overline{z}}$ the composite $\overline{f} g$ is an endomorphism of the simple object $\overline{z}$.
The perfect bilinear pairing
\begin{equation}\label{eq:mirror}
      V_{xy}^z\otimes V_{\overline{y}\overline{x}}^{\overline{z}}\longrightarrow\bbC,
      \qquad \overline{f} g=\beta(f,g)\id_{\overline{z}}
\end{equation}
pairs equal degrees and vanishes on unequal degrees.
To see why the degrees agree, observe that reflection interchanges the two Hodge indices and complex linear duality negates both.
Their composite sends $(p,-p)$ to itself.
Reflection also reverses the order of the simple objects and replaces them by their rigid duals.
With the two-point lines normalized, it sends each remaining shift to its negative.
If the reflected grading differs by $s$, a further shift by $s/2$ therefore makes the grading invariant \cite[Lem.~2.1]{hexagon:2612.01718v1}.
In particular $\beta$ identifies $V_{\overline{y}\overline{x}}^{\overline{z}}(p)$ with the complex linear dual of $V_{xy}^z(p)$.
This uses only the rigid pairing.
No Hilbert adjoint has been chosen.

\subsection{The four-point vacuum and integral degrees}\label{sub:four}
The mechanism behind both finite tests is a particular vector transported between two trees.
For the moment the degrees may be rational.

\begin{lem}\label{lem:line}
Let $x,y$ be simple objects of $\cZ(\cC)$.
Every degree $p$ occurring in any $V_{xy}^z$ satisfies $2p\in\bbZ$.
If the grading of $\bbV(x,y,\overline{y},\overline{x})$ is parallel, then each such $p$ is zero.
\end{lem}
\begin{proof}
We give the argument of \cite[Lem.~3.1 and proof of Lem.~3.4]{hexagon:2612.01718v1} for this pair.
At the tree coupling $y$ and $\overline{y}$ to the unit, the two nested cups give a vector of degree zero.
Transport to the tree coupling $x,y$ identifies this vector with $\id_{x\otimes y}$ by the snake identities.
At this second tree we have
\[
 \cZ(\cC)(\one\to x\otimes y\otimes\overline{y}\otimes\overline{x})
  \cong\bigoplus_z V_{xy}^z\otimes V_{\overline{y}\overline{x}}^{\overline{z}}
  \cong\End_{\cZ(\cC)}(x\otimes y).
\]
\begin{center}
\begin{tikzpicture}[x=1cm,y=.92cm,thick]
\foreach \i/\lab in {0/{x},1/{y},2/{\overline{y}},3/{\overline{x}}}{
 \node at (\i,1.3) {$\lab$};
 \node at (7+\i,1.3) {$\lab$};}
\draw (1,1) .. controls (1,.24) and (2,.24) .. (2,1);
\draw (0,1) .. controls (0,-.65) and (3,-.65) .. (3,1);
\draw[->,dark-blue] (3.55,.4) -- (6.45,.4) node[midway,above]{\small transport};
\draw (7,1)--(7.5,.24)--(8,1);
\draw (9,1)--(9.5,.24)--(10,1);
\draw[dark-blue,very thick] (7.5,.24)--(9.5,.24) node[midway,above]{$z$};
\fill[dark-blue] (7.5,.24) circle(1.7pt) (9.5,.24) circle(1.7pt);
\node at (7.22,.12) {$p$};
\node at (9.78,.12) {$p$};
\node[font=\small] at (1.5,-.68) {Nested cups in degree $0$};
\node[font=\small] at (8.5,-.68) {Identity component in degree $2p$};
\end{tikzpicture}
\end{center}

Let $f_{z,p,i}$ be a basis of $V_{xy}^z(p)$ and $g_{z,p,i}$ the corresponding dual basis for $\beta$.
By \eqref{eq:mirror} both vectors have degree $p$.
The transported cups correspond to
\[
          \id_{x\otimes y}\ \longleftrightarrow\
          \sum_{z,p}\left(\sum_i f_{z,p,i}\otimes g_{z,p,i}\right).
\]
The inner sum is the identity on $V_{xy}^z(p)$, in degree $2p$.
It is nonzero whenever the space is nonzero, and distinct pairs $(z,p)$ lie in independent summands.
Since the cups start in degree zero, preservation of the residue class by \eqref{eq:transversality} gives $2p\in\bbZ$.
If the grading is parallel, the same argument gives $2p=0$.
\end{proof}

\begin{thm}[Sun {\cite[Thm.~3.3]{hexagon:2612.01718v1}}]\label{thm:integral}
In the mirror normalization the three-point degrees of a positive spherical braided fusion category are integers.
\end{thm}

We explain the step from half-integrality to integrality in our setting, following \cite[Lem.~3.2, Thm.~3.3 and (3.2)]{hexagon:2612.01718v1}.
We work in the full center $\cZ(\cC)$, which is modular of rank greater than one with the positive spherical structure.
No nondegeneracy of the braiding on $\cD$ is required.

\smallskip
\noindent\emph{The unit channel.}
Set $Y=y\otimes\overline{y}$.
Consider $Y\otimes\overline{x}$ at all simple outputs.
Let $T$ be the transport from the tree coupling $y,\overline{y}$ to the tree coupling $\overline{y},\overline{x}$.
Write $T_\ell$ for its part raising degree by $\ell$, and define $A_\ell=(T^{-1})_{-\ell}T_\ell$.
Only integral jumps occur by \eqref{eq:transversality}.

At the initial tree let $P$ be the projection onto the unit channel of $Y$, tensored with $\id_{\overline{x}}$.
It has degree zero and vanishes except at output $\overline{x}$.
There, bending the output gives the four-point block of Lemma~\ref{lem:line}.
Under the identification with $\End_{\cZ(\cC)}(x\otimes y)$ the normalized cup and cap give
\[
                  P(A)=\frac{\tr(A)}{f_x f_y}\id_{x\otimes y}.
\]
Indeed the partial trace over $y$ is a scalar on $x$ by simplicity.
Taking the trace over $x$ determines this scalar, and division by $f_y$ normalizes the cup and cap.

Fix a degree $p$ occurring in some $V_{xy}^z$ and put $\ell=2p$.
The degree-$\ell$ component of the transported identity is the sum over $z$ of the projections onto $V_{xy}^z(p)$.
A projection onto $m$ copies of $z$ has categorical trace $mf_z$.
Transporting back along the reverse path gives these projections in the original endomorphism space.
When we apply $P$, only the part of $T^{-1}$ lowering degree by $\ell$ survives, since the unit channel is in degree zero.
Thus
\[
          P A_\ell P=\alpha_\ell P,\qquad
          \alpha_\ell=\frac{\sum_z f_z\dim_{\bbC}V_{xy}^z(\ell/2)}{f_x f_y}>0 .
\]

\smallskip
\noindent\emph{The signed adjoint.}
The projection $P$ need not be orthogonal for the positive Hodge metric.
We therefore append $N$ copies of
\[
 L_{\mathrm{aux}}=\bigoplus_{s\in\Irr(\cZ(\cC))}s,\qquad
 \lambda=f_{L_{\mathrm{aux}}}>1.
\]
Perform the same recoupling inside the original subtree, keeping the exterior fixed.
Denote the enlarged transport by $T_N$.
Since the exterior degrees are unchanged, sewing gives
\[
 T_{\ell,N}:=(T_N)_\ell=T_\ell\otimes\id_{L_{\mathrm{aux}}^{\otimes N}},\qquad
 (T_N^{-1})_{-\ell}=(T^{-1})_{-\ell}\otimes\id_{L_{\mathrm{aux}}^{\otimes N}}.
\]
These tensor products describe the maps in the sewn decompositions.
Set $P_N=P\otimes\id_{L_{\mathrm{aux}}^{\otimes N}}$ and $A_{\ell,N}=(T_N^{-1})_{-\ell}T_{\ell,N}$.
Then $P_N A_{\ell,N}P_N=\alpha_\ell P_N$.

For each choice of simple objects on the auxiliary strands and each simple output, choose one flat polarization on the entire enlarged block.
Write $h_0,h_1$ for its values at the two endpoints and $g_0,g_1$ for the corresponding positive Hodge metrics.
Take orthogonal direct sums over the choices of auxiliary objects.
For $v$ of degree $a$ at the initial point and $w$ of degree $a+\ell$ at the final point in a fixed block, we have
\[
 \begin{aligned}
  \ip{T_{\ell,N}v}{w}_{g_1}
   &=\epsilon_{a+\ell}\ip{T_N v}{w}_{h_1}\\
   &=\epsilon_{a+\ell}\ip{v}{T_N^{-1}w}_{h_0}\\
   &=(-1)^\ell\ip{v}{(T_N^{-1})_{-\ell}w}_{g_0}.
 \end{aligned}
\]
Here orthogonality selects the indicated components, flatness gives the middle equality,
and $\epsilon_{a+\ell}=(-1)^\ell\epsilon_a$ gives the last.
The calculation holds for every rational $a$ that occurs.
For other pairs of degrees both outer expressions vanish by orthogonality.
Writing $\dagger$ for the adjoint from $g_1$ to $g_0$, we obtain
\[
 T_{\ell,N}^\dagger=(-1)^\ell(T_N^{-1})_{-\ell},\qquad
 T_{\ell,N}^\dagger T_{\ell,N}=(-1)^\ell A_{\ell,N}.
\]

\smallskip
\noindent\emph{A vector fixed by the projection and its adjoint.}
For an output-preserving operator $H$ put $\rk_f H=\sum_z f_z\rk H_z$,
where $H_z$ acts on the multiplicity space at simple output $z$.
Sun's approximation lemma \cite[Lem.~3.2]{hexagon:2612.01718v1}, applied with $Y=y\otimes\overline{y}$ and remaining input $\overline{x}$,
gives a $g_0$-orthogonal projection $Q_N$ satisfying
\[
          \rk_f(P_N-Q_N)\leq f_y^2 f_x\lambda^N(1-\lambda^{-2})^N=:\delta_N .
\]
Since $Q_N^\dagger=Q_N$ and adjoints preserve each output rank,
\[
 \rk_f(P_N-P_N^\dagger)
   \leq \rk_f(P_N-Q_N)+\rk_f\big((P_N-Q_N)^\dagger\big)
   \leq 2\delta_N .
\]
Here both adjoints are taken at the initial tree.
The unit occurs once in $Y$, so $\rk_f P_N=f_x\lambda^N$.
For large $N$ we have $2f_y^2(1-\lambda^{-2})^N<1$ and hence $2\delta_N<\rk_f P_N$.
Consequently at some output there is a nonzero vector $v$ in $\im P_N$ killed by $P_N-P_N^\dagger$.
Indeed, injectivity on $\im P_N$ at every output would give the opposite rank inequality.

Now $P_Nv=P_N^\dagger v=v$, and hence
\[
 \begin{aligned}
  0\leq\|T_{\ell,N}v\|_{g_1}^2
    &=(-1)^\ell\ip{v}{A_{\ell,N}v}_{g_0}\\
    &=(-1)^\ell\ip{v}{P_N A_{\ell,N}P_Nv}_{g_0}\\
    &=(-1)^\ell\alpha_\ell\|v\|_{g_0}^2 .
 \end{aligned}
\]
Since $\alpha_\ell>0$, the jump $\ell$ is even.
Thus $p=\ell/2$ is integral.

\subsection{Graded fusion and the coefficient of the unit}\label{sub:graded}

\begin{defn*}[Graded fusion]
Let $t$ be a formal variable and $\Lambda=\bbZ[t,t^{-1}]$.
For simple objects $x,y,z$ define the \emph{graded multiplicity}
\[
     m_{xy}^z(t)=\sum_{p\in\bbZ}\dim_{\bbC} V_{xy}^z(p)\,t^p,
     \qquad V_{xy}^z=\cZ(\cC)(z\to x\otimes y).
\]
On $\Lambda\otimes_{\bbZ} K_0(\cZ(\cC))$ define the $\Lambda$-bilinear product $\star$ by
\[
          x\star y=\sum_{z\in\Irr(\cZ(\cC))}m_{xy}^z(t)\,z .
\]
This sum records the graded multiplicities of the simple objects in $x\otimes y$.
Here an object denotes its class, and $[v:z]$ denotes the coefficient of $z$ in a formal sum $v$.
We also extend the ordinary tensor product $\otimes$ by $\Lambda$-bilinearity.
We call $x\star y$ \emph{fixed} if $x\star y=x\otimes y$.
\end{defn*}

Thus $m_{xy}^z(1)=[x\otimes y:z]$, while $m_{xy}^z(-1)$ is the even dimension minus the odd dimension of $V_{xy}^z$.
For example, the polynomials $2$ and $1+t$ both give multiplicity two at $t=1$,
but the first places both copies in degree zero and the second places one in each of degrees zero and one.
Since every coefficient is nonnegative, fixedness means that every $V_{xy}^z$ is concentrated in degree zero.
For the same reason a constant sum of graded multiplicities forces each summand to be constant.

Direct sums add the polynomials and tensor products multiply them, since the degrees add under sewing.
The two decompositions in \eqref{eq:recouple} have the same Hodge numbers, hence
\[
 \sum_a m_{xy}^a(t)m_{az}^w(t)=\sum_b m_{yz}^b(t)m_{xb}^w(t).
\]
These are the coefficients of $w$ in $(x\star y)\star z$ and $x\star(y\star z)$.
Thus $\star$ is associative even when transport mixes degrees \cite[Prop.~3.27]{2406.07459}.
Inserting the unit leaves the normalized two-point lines unchanged, so $\one\star x=x$.
Permuting the three objects $x,y,\overline{z}$ gives $m_{xy}^z=m_{yx}^z=m_{x\overline{z}}^{\overline{y}}$, so $\star$ is commutative.
Reflection \eqref{eq:mirror} gives $m_{xy}^z=m_{\overline{y}\overline{x}}^{\overline{z}}$.

For a braided fusion subcategory $\cA$ of the center and $x\in\Irr(\cA)$, write $N_x^{\cA}(t)$ for the matrix of $v\mapsto x\star v$ on the span of $\Irr(\cA)$.
It specializes to the ordinary matrix $N_x^{\cA}$ of \S\ref{sub:verlinde}.
With $y$ indexing the input column we have
\begin{equation}\label{eq:matrices}
 \begin{aligned}
 (N_x^{\cA}(t))_{zy}&=m_{xy}^z(t),&
 (N_x^{\cA}(t))^{\mathsf T}&=N_{\overline{x}}^{\cA}(t),\\
 N_x^{\cA}(t)N_y^{\cA}(t)&=\sum_z m_{xy}^z(t)N_z^{\cA}(t).
 \end{aligned}
\end{equation}
Indeed $m_{xy}^z=m_{x\overline{z}}^{\overline{y}}=m_{\overline{x} z}^y$ gives the transpose identity, and the product formula is associativity.
In particular $N_u^{\cD}(t)$ is symmetric, and $N_u^{\cD}(t)=N_u^{\cD}(1)$ means that every $u\star y$ with $y\in\Irr(\cD)$ is fixed.

\begin{lem*}[Constancy on tensor powers]
Let $\cA$ be a fusion subcategory of $\cZ(\cC)$ and $x\in\Irr(\cA)$.
If $N_x^{\cA}(t)$ is constant, then $N_z^{\cA}(t)$ is constant for every simple summand $z$ of $x^{\otimes j}$ with $j\geq1$.
\end{lem*}
\begin{proof}
Starting at the unit and multiplying successively by $x$ gives the ordinary class $[x^{\otimes j}]$, since every column of $N_x^{\cA}(t)$ is constant.
By associativity the matrix of left multiplication by this class is
\begin{equation}\label{eq:propagate}
       N_x^{\cA}(t)^j
          =\sum_{z\in\Irr(\cA)}[x^{\otimes j}:z]\,N_z^{\cA}(t).
\end{equation}
Every Laurent coefficient on the right is nonnegative in each entry.
Since the left side is constant, each matrix with positive multiplicity must be constant.
\end{proof}

For $x=u$, Proposition~\ref{lem:generator} puts every noninvertible simple object of $\cD$ in $u^{\otimes 2}$.
For any invertible simple object $a$ of $\cD$, the simple object $a\otimes u$ is noninvertible and $a$ occurs in $(a\otimes u)\otimes u$ by self-duality of $u$.
Hence $a$ occurs in $u^{\otimes 3}$.
Thus $\cD=\langle u\rangle$, and \eqref{eq:propagate} shows that condition~\ref{it:matrix} of Criterion~\ref{crit:finite} fixes the entire graded multiplication table of $\cD$.

\begin{nota*}[The coefficient of the unit]
For formal sums $v,w$ put
\[
        (v,w)_0=[v\star w:\one]=\sum_z[v:z][w:\overline{z}].
\]
Indeed the normalized two-point line gives $[x\star y:\one]=\delta_{y,\overline{x}}$.
This pairing is $\Lambda$-bilinear and retains the full Laurent polynomial at the unit.
In particular the subscript $0$ refers to the unit, whereas $[t^0]$ extracts a constant term.
\end{nota*}

For a four-point block, cutting between the first two and the last two objects gives
\[
     (x\star y,z\star w)_0=\sum_a m_{xy}^a(t)m_{zw}^{\overline{a}}(t).
\]
The right side counts the degrees on the two vertices joined along $a$ and $\overline{a}$.
By associativity and commutativity, either cut computes the coefficient of $\one$ in $x\star y\star z\star w$.
Thus
\begin{equation}\label{eq:cut}
       (x\star y,z\star w)_0=(x\star z,y\star w)_0 .
\end{equation}

\begin{lem}\label{lem:detect}
Suppose $v$ has nonnegative Laurent coefficients in the basis of simple objects and $w$ is the class of an ordinary object.
If $(v,w)_0$ is constant, then $[v:z]$ is constant for every $z$ with $[w:\overline{z}]>0$.
\end{lem}
\begin{proof}
The coefficient of a nonzero power of $t$ in $(v,w)_0$ is a sum of nonnegative integers.
Each contribution must vanish.
An index with $[w:\overline{z}]>0$ therefore contributes no nonconstant coefficient to $[v:z]$.
\end{proof}

The next observation propagates vanishing from two products with duals to a product that can have arbitrarily large multiplicities.
\begin{lem}\label{lem:cut}
If $b\star\overline{b}$ and $c\star\overline{c}$ are fixed, then $b\star c$ is fixed.
\end{lem}
\begin{proof}
By \S\ref{sub:graded} the pairing matches the coefficients of $z$ and $\overline{z}$.
Reflection identifies them, so \eqref{eq:cut} gives
\[
  \sum_z m_{bc}^z(t)^2=(b\star c,\overline{b}\star\overline{c})_0
               =(b\star\overline{b},c\star\overline{c})_0 .
\]
The right side is constant.
Any nonzero exponent $p$ in $m_{bc}^z$ would contribute positively at $2p$ on the left.
\end{proof}

\begin{cor}\label{cor:parity}
If the degrees in each nonzero $V_{xy}^z$ have one parity, which can depend on $z$, then $x\star y$ is fixed.
In particular a multiplicity-free tensor product gives a fixed graded product.
\end{cor}
\begin{proof}
We use Sun's parity argument \cite[Lem.~3.4]{hexagon:2612.01718v1} for the fixed pair $x,y$.
By \eqref{eq:mirror} the summand for $z$ in the four-point block of Lemma~\ref{lem:line} has degrees $p+p'$ with $p,p'$ occurring in $V_{xy}^z$.
By Theorem~\ref{thm:integral} these are integral degrees, and the parity hypothesis makes each sum even.
The parity may vary with $z$ because each sum is taken within a single channel.
Thus \eqref{eq:transversality} makes the grading parallel and Lemma~\ref{lem:line} gives vanishing.
For a multiplicity-free product every nonzero vertex space is one-dimensional, hence has only one degree.
\end{proof}

\subsection{A matrix criterion for unitarizability}\label{sub:criterion}
We will use the following compactness criterion of Galindo, Rowell and Ruan \cite[Cor.~8.10(iii)]{2611.27972v2}.
For a braided fusion category generated by a nonzero object $u$, unitarizability is equivalent to relative compactness of the pure braid image on the vacuum spaces of $u$ for every number of strands.
The spaces computed in the full subcategory generated by $u$ are the same spaces $V_j$ that we have been using.

For the passage back to $\cC$ we need two results on module categories.
A finite semisimple module category over a unitary fusion category admits a unitary module model by \cite[Cor.~4.14]{MR4724964}.
The dual of a unitary fusion category with respect to such an indecomposable module category is unitarizable by \cite[Thm.~5.3]{MR3021796}.

\begin{lem}\label{lem:descent}
If a unitary fusion category admits a dominant tensor functor to a fusion category $\cB$, then $\cB$ is unitarizable.
\end{lem}
\begin{proof}
Let $F:\cU\to\cB$ be the given functor.
Equip $\cB$ with the left $\cU$-action $V\triangleright Y=F(V)\otimes Y$.
The unit is simple and hence belongs to one indecomposable module summand.
Dominance puts every simple object in that summand, so the module is indecomposable.
The two results above apply to $\End_{\cU}(\cB)$, the category of module endofunctors with tensor product given by composition.

Right multiplication by $Y$ commutes with the left action.
This gives a tensor functor from $\cB^{\rev}$, the category with tensor product in reverse order, into $\End_{\cU}(\cB)$.
Indeed a module transformation between right multiplications by $Y$ and $Z$ has component $\id_{F(V)}\otimes f$ at $F(V)$,
where $f:Y\to Z$ is its component at $\one$.
Dominance splits each $B$ off some $F(V)$, so naturality gives $\id_B\otimes f$ at $B$.
Conversely every $f$ defines such a transformation, so the functor is fully faithful.
Its replete image is closed under summands since idempotents split in $\cB$.
Restricting a unitary model of the dual to this full fusion subcategory and reversing its tensor product gives the result.
\end{proof}

\begin{prop}[Matrix criterion]\label{prop:matrix}
Let $\cC$ be pseudo-unitary of type $G+kn$ with $k\geq1$.
In the mirror normalization,
\[
                   \cC\text{ is unitarizable}
                  \quad\Longleftrightarrow\quad N_u^{\cD}(t)=N_u^{\cD}(1).
\]
\end{prop}
\begin{proof}
Assume first that the matrix is constant.
Choose a fusion tree that starts at the unit, tensors successively with $u$ and ends at the unit.
All intermediate simple objects lie in $\cD$.
At each step the space of choices for the vertex contributes one entry of $N_u^{\cD}(t)$ to the graded dimension.
In particular, with row and column indexed by the unit,
\[
       \sum_{p\in\bbZ}\dim_{\bbC}V_j(p)t^p
                 =\big(N_u^{\cD}(t)^j\big)_{\one,\one}.
\]
Indeed, expanding the matrix power sums over the intermediate simple objects, and sewing multiplies the graded dimensions along each path.
When the matrix is constant this places $V_j$ in degree zero for every $j$.
The flat polarization on each nonzero block is definite up to sign.
Thus each pure braid image has compact closure, and the compactness criterion unitarizes the full subcategory generated by $u$.
The restriction of $U$ to that subcategory is already dominant, since $U(u)$ contains $X$ and $X^{\otimes 2}$ contains every simple object of $\cC$.
Lemma~\ref{lem:descent} proves unitarizability of $\cC$.

Conversely a unitary model of $\cC$ gives a unitary braided model of its center \cite[Prop.~5.24]{MR3021796}.
The ribbon structures agree by uniqueness of the positive spherical structure.
The resulting unitary block representations allow a polarizable grading of type $(0,0)$ on all blocks, compatible with sewing and reflection.
Compare this grading to the chosen one by uniqueness up to shifts, as in \cite[Lems.~2.1--2.2]{hexagon:2612.01718v1}.
On a nonzero $V_{xy}^z$ the only possible degree after shifting is
\[
                       s(x)+s(y)-s(z).
\]
On $V_{\overline{y}\overline{x}}^{\overline{z}}$ the shift has the opposite sign.
The perfect pairing \eqref{eq:mirror} pairs equal degrees, so both shifts must vanish on this pair of spaces.
All normalized three-point spaces are therefore concentrated in degree zero, giving the required matrix equality.
\end{proof}

There are two distinct uses of the object $u$.
The matrix equality gives compactness on every vacuum power in $\langle u\rangle$.
Dominance for descent only uses the occurrence of $X$ in $U(u)$.
The support statement of Proposition~\ref{lem:generator} is needed to recover the matrix from a single block.

\begin{rem*}[The role of the ambient category]
More generally, let $u$ be a self-dual noninvertible simple object of a positive spherical modular category $\cA$ and put $\cD=\langle u\rangle$.
Suppose that $u^{\otimes 2}$ contains every noninvertible simple object of $\cD$.
The five conditions of Criterion~\ref{crit:finite} are then equivalent with $\cD$ in place of $\cC$ in \ref{it:unitary},
using the blocks of $\cA$ and restricting its mirror grading to $\cD$.
Indeed the argument with the vacuum powers gives \ref{it:matrix} $\Rightarrow$ \ref{it:unitary} directly for $\cD$.
Conversely, if $\cD$ is unitarizable, the braid image on $V_6$ has compact closure by \cite[Cor.~8.10(ii)]{2611.27972v2}.
Averaging a positive definite form over this closure gives \ref{it:braid}.
The arguments in \S\ref{sub:tests} use only the stated support property and the ambient modular functor to recover \ref{it:matrix} from \ref{it:parity} or \ref{it:braid}.
As above, \ref{it:matrix} implies \ref{it:zero} and hence \ref{it:parity}.
\end{rem*}

\subsection{Two flat forms on a four-point curve}
For the six-strand test we need a way of detecting parallelism even if the degrees are consecutive.
We prove the following fact directly from \eqref{eq:transversality}.

\begin{lem}\label{lem:flat}
Let a polarized complex variation of Hodge structure of weight zero on a compact connected complex orbifold curve admit a flat positive definite Hermitian form.
Then its grading is parallel.
\end{lem}
\begin{proof}
We use two flat forms.
Write $h$ for the polarization, which makes distinct degrees orthogonal, and $h_+$ for the additional positive definite form.
The latter need not make the degrees orthogonal.
The positive Hodge metric obtained by correcting the signs of $h$ need not be flat and plays no role in this proof.

Let $p$ be the largest degree present, $F=E_p$ and $r=\rk F$.
By \eqref{eq:transversality}, $\nabla^{0,1}$ preserves $F$, so $F$ is a holomorphic subbundle for the flat holomorphic structure.
Changing the overall sign of $h$ if necessary, we can take $h$ positive on $F$.
In a local flat chart choose a nowhere zero holomorphic section $s$ of $\det F$.
The function
\[
             \varphi=\log\frac{\ip{s}{s}_{\bigwedge^r h_+}}
                                     {\ip{s}{s}_{\bigwedge^r h}}
\]
is globally defined, since replacing $s$ by a holomorphic multiple changes numerator and denominator by the same factor.
The function is invariant under the finite chart groups.

In a flat frame with complex coordinate $z$ write $s'=\partial_z s$.
For either constant exterior form $k$ set
\[
 s'_{\perp,k}=s'-s\frac{\ip{s}{s'}_k}{\ip{s}{s}_k}.
\]
Holomorphicity of $s$ gives
\[
 \partial_{\overline{z}}\partial_z\log\ip{s}{s}_k
 =\frac{\ip{s'}{s'}_k\ip{s}{s}_k-|\ip{s}{s'}_k|^2}{\ip{s}{s}_k^2}
 =\frac{\ip{s'_{\perp,k}}{s'_{\perp,k}}_k}{\ip{s}{s}_k}.
\]
For $k=\bigwedge^r h_+$ the right side is nonnegative.
For $k=\bigwedge^r h$ write $s$ locally as a wedge of $r$ sections of $F$.
By the $(1,0)$ relation in \eqref{eq:transversality}, differentiating replaces at most one factor by a vector in $E_{p-1}$.
Thus
\[
           s'\in\det F\oplus\left(\left(\bigwedge^{r-1} F\right)\wedge E_{p-1}\right).
\]
These summands are $k$-orthogonal.
The second is negative definite when nonzero, since precisely one factor has the opposite sign.
The logarithmic derivative $\partial_{\overline{z}}\partial_z\log\ip{s}{s}_k$ is therefore nonpositive.
The two perpendicular components have been computed separately for the two exterior forms.

Hence $\varphi$ is subharmonic.
The maximum principle on the compact connected orbifold curve makes it constant.
Both logarithmic second derivatives vanish.
Positivity of $\bigwedge^r h_+$ then implies $s'\in\bbC s$.
Since $s$ is holomorphic, $\det F$ is parallel.
So is $F$, recovered as the kernel of $v\mapsto v\wedge s$.
Its $h$-orthogonal complement is parallel and is precisely the sum of the remaining degree subbundles.
Restrict both flat forms to this complement and repeat.
\end{proof}

\subsection{Recovering the matrix from five or six points}\label{sub:tests}
We prove that each of conditions \ref{it:parity} and \ref{it:braid} of Criterion~\ref{crit:finite} implies \ref{it:matrix}.
Both proofs fuse the outer pairs of $u$.
With five inputs this leaves one trivalent vertex.
With six inputs the middle component has a cross-ratio, so the previous lemma applies.

\begin{lem}[Five points]\label{lem:five}
If $V_5$ has only one parity, then $N_u^{\cD}(t)=N_u^{\cD}(1)$.
\end{lem}
\begin{proof}
Let $P_5(t)=\sum_p\dim_{\bbC} V_5(p)t^p$.
Fuse the first pair of copies of $u$ to $a$ and the last pair to $\overline{b}$.
The middle vertex is $V_{au}^b$.
Thus for each $a,b$ the contribution to $V_5$ is
$V_{uu}^a\otimes V_{au}^b\otimes V_{uu}^{\overline{b}}$.
Since $m_{uu}^{\overline{b}}=m_{uu}^b$, sewing gives
\begin{equation}\label{eq:five}
        \begin{tikzpicture}[x=.96cm,y=.92cm,baseline=0,thick]
        \foreach \j in {0,1,2,3,4} \node at (\j,1.04) {$u$};
        \draw (0,.78)--(.5,-.05)--(1,.78) (2,.78)--(2,-.05)
              (3,.78)--(3.5,-.05)--(4,.78);
        \draw[dark-blue,very thick] (.5,-.05)--(2,-.05) node[midway,below] {$a$}
              --(3.5,-.05) node[midway,below] {$\overline{b}$};
        \foreach \j in {.5,2,3.5} \fill[dark-blue] (\j,-.05) circle(1.7pt);
        \end{tikzpicture}
        \qquad
        P_5(t)=\sum_{a,b\in\Irr(\cD)}
                 m_{uu}^a(t)\,m_{au}^b(t)\,m_{uu}^b(t).
\end{equation}
The term $a=b=u$ is nonzero by \eqref{eq:lifts}.
Since $P_5$ has nonnegative coefficients, the parity hypothesis says precisely that $|P_5(-1)|=P_5(1)$.
In particular there can be no two nonzero terms of opposite parity, even within one summand of \eqref{eq:five}.

Let $a,b$ be noninvertible.
By Proposition~\ref{lem:generator} choose nonzero homogeneous vectors $v\in V_{uu}^a(r)$ and $w\in V_{uu}^{\overline{b}}(s)$.
The summand of \eqref{eq:five} for $(a,b)$ gives injections
\[
              V_{au}^b(p)\longrightarrow V_5(r+p+s),\qquad
              f\longmapsto v\otimes f\otimes w .
\]
The shift $r+s$ is the same for every $p$ in this middle space.
Thus all its degrees have the same parity.
If $a$ or $b$ is invertible, $V_{au}^b$ has dimension at most one by rigidity.
Corollary~\ref{cor:parity} now fixes $a\star u$ for every $a\in\Irr(\cD)$.
By commutativity these products give the columns of $N_u^{\cD}(t)$.
\end{proof}

\begin{lem}[Six strands]\label{lem:six}
If the six-strand braid group preserves a positive definite Hermitian form on $V_6$, then $N_u^{\cD}(t)=N_u^{\cD}(1)$.
\end{lem}
\begin{proof}
The positive form on $V_6$ defines a flat positive form on $\bbV(u,u,u,u,u,u)$.
Indeed, with the last point at infinity the pure monodromy is generated by disk braids on the remaining points and frame rotations.
The rotations act by phases, and the form extends over the boundary in the finite orbifold charts.

Attach a fixed three-point sphere at each end of a varying four-point sphere.
The dotted circles indicate the nodes, and the box records the cross-ratio on the underlying four-point curve.
\begin{center}
\begin{tikzpicture}[x=1.02cm,y=.95cm,thick]
 \foreach \j in {0,1,2,3,4,5} \node at (\j,1.05) {$u$};
 \draw (0,.8)--(.5,0)--(1,.8) (2,.8)--(2,.39) (3,.8)--(3,.39)
       (4,.8)--(4.5,0)--(5,.8);
 \draw[dark-blue] (.5,0)--(1.75,0) (3.25,0)--(4.5,0);
 \draw[dark-blue,rounded corners=2pt] (1.75,-.39) rectangle (3.25,.39);
 \node[dark-blue] at (2.5,0) {$\overline{\mathcal M}_{0,4}$};
 \draw[dark-blue,densely dotted] (1.17,0) circle(3.6pt) (3.83,0) circle(3.6pt);
 \node at (1.17,.43) {$a$};
 \node at (3.83,.43) {$\overline{a}$};
 \fill[dark-blue] (.5,0) circle(1.7pt) (4.5,0) circle(1.7pt);
 \node[font=\small] at (2.5,-.73) {Vary only the middle component};
\end{tikzpicture}
\end{center}
The sewing isomorphism of local systems \cite[\S2.4, separating gluing]{2406.07459} on this boundary stratum contains the summand
\[
        V_{uu}^a\otimes\bbV(a,u,u,\overline{a})\otimes V_{uu}^{\overline{a}}.
\]
The two normalized two-point lines at the nodes have been absorbed by rigidity.
For noninvertible $a$, Proposition~\ref{lem:generator} supplies nonzero vectors in both outer factors.
In terms of the corresponding inclusions $i_a:a\to u^{\otimes 2}$ and $i_{\overline{a}}:\overline{a}\to u^{\otimes 2}$, the map on fibers is
\[
 \cZ(\cC)(\one\to a\otimes u\otimes u\otimes\overline{a})\longrightarrow V_6,\qquad
 f\longmapsto(i_a\otimes\id_u\otimes\id_u\otimes i_{\overline{a}})f .
\]
Both inclusions split by semisimplicity, so this map is injective.
By naturality of the braiding, a pure braid on the four objects acts through the six-strand braid obtained by doubling the two outer strands, up to frame rotations.
These rotations act by scalars of modulus one.
Pulling back the invariant form on $V_6$ thus gives a flat positive definite form on the four-point system.
Only injectivity is used for positivity, so the other summands in the sewing decomposition need not be orthogonal to this one.
Lemma~\ref{lem:flat} makes its grading parallel, and Lemma~\ref{lem:line} gives $a\star u=a\otimes u$.
For invertible $a$ the same equality follows from multiplicity-freeness.
Thus $u\star a=u\otimes a$ for every simple object $a$ of $\cD$, as required.
\end{proof}

\begin{proof}[Proof of the equivalences in Criterion~\ref{crit:finite}]
Proposition~\ref{prop:matrix} proves the equivalence of \ref{it:unitary} and \ref{it:matrix}.
The fusion tree in its proof puts every $V_j$ in degree zero under \ref{it:matrix}, giving \ref{it:zero} and hence \ref{it:parity}.
Lemma~\ref{lem:five} shows that \ref{it:parity} implies \ref{it:matrix}.
A unitary braided model of the center supplies the invariant form in \ref{it:braid} whenever \ref{it:unitary} holds.
Conversely, Lemma~\ref{lem:six} shows that \ref{it:braid} implies \ref{it:matrix}.
\end{proof}

\begin{rem}[A rational-degree version of the parity test]
Before using Theorem~\ref{thm:integral}, work over $\bbZ[t^{1/M},t^{-1/M}]$ for a common denominator $M$ of the three-point degrees.
Sewing and reflection still give the graded identities we need.
We work with the support of $P_5$ directly, without evaluating at $-1$.
Suppose the support of $P_5$ is contained in a single coset of $2\bbZ$ in $\bbQ$.
We explain why this already implies condition~\ref{it:matrix} of Criterion~\ref{crit:finite}.

Choose any degree $p$ in $V_{uu}^u$, which is nonzero by Proposition~\ref{lem:generator}.
The pairs $(\one,u)$ and $(u,u)$ in \eqref{eq:five} contribute $p$ and $3p$, respectively.
By nonnegativity both exponents occur, so $2p\in2\bbZ$ and $p\in\bbZ$.
For any degree $q$ in $V_{uu}^b$, the pair $(u,b)$ contributes $p+2q$, so $q$ is integral as well.
The two outer shifts in the proof of Lemma~\ref{lem:five} are now integral.
For noninvertible $a,b$, every nonzero $V_{au}^b$ therefore has integral degrees of one parity.

For invertible $y$ let $c=y\otimes u$.
Taking the coefficient of $y$ in $(y\star u)\star u=y\star(u\star u)$ and using symmetry gives
\[
             (m_{yu}^c)^2=m_{yu}^c m_{cu}^y=m_{uu}^{\one}=1 .
\]
Indeed only $\one$ in $u\star u$ can contribute to $y$ after multiplication by $y$.
Thus $m_{yu}^c=1$, which also treats invertible outputs by symmetry.
For each pair $(a,u)$ the four-point block now has only even degrees by \eqref{eq:mirror}.
Apply \eqref{eq:transversality} and Lemma~\ref{lem:line} directly to conclude.
\end{rem}

\section{Second indicators and the proof of Theorem A}\label{sec:average}

It remains to prove that the equivalent conditions of Criterion~\ref{crit:finite} hold automatically at $m=n$ for a pseudo-unitary category.
The key calculation compares the second indicator of $J(X)$ with the dimension of its endomorphism algebra.
We carry it out for arbitrary $k\geq1$ under the hypothesis $K=G$, so it will also apply in the proof of Theorem~\ref{thm:three}.
This hypothesis means that every invertible simple object of $\cC$ admits an invertible lift.
It holds for $k=1$ since each $\ell_g$ is an integer between $0$ and $k/2$.
We will verify it separately for $\bbZ/3\bbZ+6$.

\subsection{Monodromy characters and the neutral component}
Write $Y_a$ for the unique invertible lift of $a\in G$.
For simple $z$ in the center, the double braiding on $Y_a\otimes z$ is a scalar
\[
                      \mu_a(z)=S_{Y_a,z}/f_z .
\]
The hexagons give $\mu_{a+b}(z)=\mu_a(z)\mu_b(z)$ and
$\mu_a(z)=\mu_a(i)\mu_a(l)$ for every constituent $z$ of $i\otimes l$.
Thus each $z$ determines a character of $G$.
We call the subcategory of trivial character the neutral component.
It is precisely $\cD=\cP'$.

The restriction $(a,b)\mapsto\mu_a(Y_b)$ is a symmetric bicharacter.
Its radical consists of those $a$ for which $\mu_a(Y_b)=1$ for every $b$.
Set
\[
 T=G[2]=\ker(2:G\to G),\qquad
 2G=\im(2:G\to G),\qquad \tau=|T|.
\]

For $f\ne0$ let $Z_f$ be the unique simple object of the center with pointed part $\one\oplus f$.
Put $\psi_f(a)=\mu_a(Z_f)$ and $\psi_0(a)=1$.
To identify the pointed constituents of $J(g)$ we need the dependence of $\psi_f(a)$ on both variables.

\begin{lem}\label{lem:orth}
For $a\in G$ we have
\begin{equation}\label{eq:orth}
       \sum_{z\in\Irr(\cZ(\cC))}[I(\one):z]f_z\mu_a(z)=D\delta_{a,0}.
\end{equation}
The map $(f,a)\mapsto\psi_f(a)$ is a nondegenerate symmetric bicharacter of $G$.
Moreover $\mu_a(Y_f)=\psi_f(a)^2$.
The radical of $(a,f)\mapsto\mu_a(Y_f)$ is $T$, and the invertible simple objects of $\cD$ are exactly $Y_s$ for $s\in T$.
\end{lem}
\begin{proof}
The sum in \eqref{eq:orth} is $S_{I(\one),Y_a}$, so the second formula of \eqref{eq:Srow} proves the identity.
Proposition~\ref{prop:branch} gives
\[
 I(\one)\cong\one\oplus u\oplus\bigoplus_{f\ne0}Z_f .
\]
The first two terms have trivial character and together have dimension $\alpha$.
Each $Z_f$ also has dimension $\alpha$.
Dividing \eqref{eq:orth} by $\alpha$ gives
\[
                \sum_{f\in G}\psi_f(a)=n\delta_{a,0}.
\]
Taking the scalar product of characters with any $\chi\in\widehat G$ gives multiplicity one.
Thus $f\mapsto\psi_f$ is a bijection from $G$ to $\widehat G$.

To prove symmetry we use \eqref{eq:localbranch} away from the local unit.
Fix $f\ne0$.
The single copy of $\one$ in $U(Z_f)$ gives a unique local simple summand $\xi_f$ of $\Res(Z_f)$ with $\Forg(\xi_f)\cong\one$.
By adjunction $Z_f$ occurs in $\Ind(\xi_f)$.
Both objects have dimension $\alpha$ by Proposition~\ref{prop:branch} and \eqref{eq:ratio}, so $\Ind(\xi_f)\cong Z_f$.

Inside the local category, identified with $\cZ(\Vect_G)$, the simple objects with underlying object $\one$ centralize one another.
Indeed the relative half-braidings with $\one$ are the canonical unit maps.
Any two simple local objects with underlying object $a$ differ by tensoring with such a simple object over $\one$.
The local $S$-matrix is a bicharacter, since this category is pointed.
It follows that $S^{\mathrm{loc}}_{\xi_f,\eta}$ takes a common value on all local simples $\eta$ with $\Forg(\eta)\cong a$.

Apply \eqref{eq:localbranch} with $A_0$ and $z=Y_a$.
Since $\Res(Y_a)$ is itself a local simple object with underlying object $a$, the common value is
\[
       S^{\mathrm{loc}}_{\xi_f,\Res(Y_a)}
          =\frac{S_{Z_f,Y_a}}{\alpha}=\psi_f(a).
\]
Now take $z=Z_a$ with $a\ne0$.
The local summands of $\Res(Z_a)$ have underlying objects $\one$ and $a$, each once.
Applying the formula again gives
\[
            S_{Z_f,Z_a}=\alpha\big(1+\psi_f(a)\big).
\]
Symmetry of $S$ gives $\psi_f(a)=\psi_a(f)$, and the same equality holds when either variable is zero.
Each $\psi_a$ is a character, so symmetry makes $f\mapsto\psi_f$ a homomorphism.
The bijectivity proved above gives nondegeneracy.

For $f\ne0$, duality and the pointed parts give $\overline{Z_f}\cong Z_{-f}$ and
$Y_f\otimes Z_{-f}\cong Z_f$.
Hence $\mu_a(Y_f)=\psi_f(a)^2=\psi_f(2a)$, which also holds for $f=0$.
All these scalars equal one precisely when $2a=0$.
This proves the radical assertion in our setting.
Compare \cite[Lem.~3.13 and Thm.~3.14]{2611.11240}.
\end{proof}

\subsection{Restriction when every invertible object lifts}\label{sub:ind}
Recall $U_{\cD}\dashv J$ from the introduction.
Put
\[
 W=J(X),\qquad A=\{z\in\Irr(\cD):h_z=2\},\qquad
 B=\{z\in\Irr(\cD):h_z=0\}.
\]
Thus $A$ is the set of simple objects associated to unordered pairs in the neutral component, while the members of $B$ have no pointed part.
By adjunction $[W:z]=\kappa_z$ for $z\in\Irr(\cD)$.

\begin{lem}\label{lem:moments}
One has $J(\one)\cong\one\oplus u$ and $J(s)\cong Y_s\oplus u_s$ for $s\in T$, where $u_s=Y_s\otimes u$.
For $g\notin T$, the object $J(g)\cong J(-g)$ is a self-dual simple object in $A$ and
\[
     U(J(g))\cong g\oplus(-g)\oplus X^{\oplus k},\qquad
     \theta_{J(g)}=\theta_{Y_g}^{-1}.
\]
These objects are indexed by the unordered pairs $\{g,-g\}$ in $G\setminus T$, and
\begin{equation}\label{eq:mom}
 \begin{aligned}
 [W:W]&=\sum_{z\in\Irr(\cD)}\kappa_z^2=2+k^2n,\\
 |A|&=(n-\tau)/2,\qquad
 \sum_{b\in B}\kappa_b^2=2+\tfrac12 k^2(n-\tau).
 \end{aligned}
\end{equation}
\end{lem}
\begin{proof}
Since $K=G$, the dimension of $\cD$ is $D^2/n$.
Dominance from Proposition~\ref{lem:generator} and \eqref{eq:ratio} give $f_{J(V)}=\alpha f_V$.
Both $\one$ and $u$ occur in $J(\one)$, and their dimensions sum to $\alpha$.
The assertion for $s\in T$ follows from \eqref{eq:projection}.

For distinct $g,f\in G$, the simple object with pointed part $g\oplus f$ is $Y_g\otimes Z_{f-g}$ by Proposition~\ref{prop:branch}.
Its character, by Lemma~\ref{lem:orth}, is
\[
                   \psi_g^2\psi_{f-g}=\psi_{g+f} .
\]
Thus the pair belongs to $\cD$ precisely when $f=-g$.
If $g\notin T$, neither $Y_g$ nor $Y_g\otimes u$ is neutral.
Adjunction now identifies both $J(g)$ and $J(-g)$ with the simple object for $\{g,-g\}$.
Dualizing this object preserves its pointed part, proving self-duality.

The underlying object of $Y_{-g}\otimes J(g)$ contains $\one$.
This simple object occurs in $I(\one)$, so its twist is one.
Its factors centralize each other, and $\theta_{Y_{-g}}=\theta_{Y_g}$.
Balancing therefore gives the asserted twist of $J(g)$.

Finally, comparing the coefficients of the irrational number $d$ in
\[
  \sum_{z\in\Irr(\cD)}\kappa_z(h_z+\kappa_z d)=f_W
       =\alpha d=kn+(2+k^2n)d
\]
gives the first assertion in \eqref{eq:mom}.
Outside $B$, each of the $\tau$ objects $u_s$ and the $(n-\tau)/2$ objects in $A$ contributes $k^2$ to this sum of squares.
The remaining terms give the asserted formula for $B$.
\end{proof}

For odd $n$ the count for $B$ agrees with the factorizable calculation of Schopieray, Wang and Yu \cite[Prop.~4.4, Cor.~4.5 and Note~4.6]{2611.11240}.
In this case they also show that $\kappa_b^2$ divides $k^2 n+4$.
For $n=41$ and $k=1$ the weighted count is $\sum_{b\in B}\kappa_b^2=22$.
Since $3^2\mid45$, even with the divisibility condition the possibilities
$22=3^2+13\cdot1^2=2\cdot3^2+4\cdot1^2$ remain.
We need a further argument to force all multiplicities to be one.

For later use we record two consequences of \eqref{eq:projection} valid for all $k$ under the assumption $K=G$.
\begin{equation}\label{eq:common}
\begin{aligned}
 (\one\oplus u)\otimes z&\cong J(U(z)) &&(z\in\cD),\\
 J(g)\otimes b&\cong J(g\otimes U(b))\cong W^{\oplus\kappa_b}
                   &&(b\in B,\ g\in G).
\end{aligned}
\end{equation}
At $z=u$ the first identity gives $u^{\otimes 2}\cong\one\oplus W^{\oplus k}$ by cancellation.

\subsection{Averaging second indicators}\label{sub:average}
If $n$ is odd, the monodromy character of a self-dual simple object equals its inverse and hence is trivial.
Only neutral summands of $I(X)$ can then contribute to its second indicator.
For even $n$ a nontrivial character may have order two.
Averaging over $G$ will isolate the neutral contribution uniformly for both parities of $n$.

Put $\epsilon=\nu_X\in\{1,-1\}$.
The nondegenerate self-duality form on $u$ remains nondegenerate under the pivotal functor $U$.
Its restriction to the unique copy of $\one$ in $U(u)$ is nondegenerate, since that copy cannot pair with $X$.
The transposition sign of the restricted form is positive, so $\nu_u=1$.
For $k=1$ the same argument on the unique copy of $X$ gives $\epsilon=1$.

\begin{prop}\label{prop:avg}
Under the hypothesis $K=G$ one has
\begin{equation}\label{eq:defect}
 \nu_2(W)=kn+2\epsilon,\qquad
 \sum_{z\in\Irr(\cD)}\kappa_z(\kappa_z-\nu_z)=k(k-1)n+2(1-\epsilon).
\end{equation}
\end{prop}
\begin{proof}
The modular formula in \eqref{eq:indicators} gives an indicator as a sum over two inputs.
We weight those inputs by their monodromy characters so that averaging will retain precisely the neutral outputs.
In $\bbC\otimes_{\bbZ} K_0(\cC)$ put
\[
 \cF_a^\pm=\frac1D\sum_{i\in\Irr(\cZ(\cC))}f_i\theta_i^{\pm2}\mu_a(i)[U(i)] .
\]
To discard any term proportional to $[X^{\otimes 2}]$, use the functional
\[
                 \lambda(v)=[v:X]-kn[v:\one].
\]
It vanishes on $[X^{\otimes 2}]$ by \eqref{eq:rules}.
Multiplying the two formal sums gives
\[
 \begin{aligned}
 \cF_a^+\otimes\cF_a^-&=\sum_z\mu_a(z)[U(z)]
     \frac1{D^2}\sum_{i,l}[i\otimes l:z]f_if_l\theta_i^2\theta_l^{-2}\\
   &=\sum_z\mu_a(z)\nu_z[U(z)].
 \end{aligned}
\]
Character orthogonality and the two adjunctions give
\begin{equation}\label{eq:weighted}
 \begin{aligned}
 \frac1n\sum_{a\in G}\lambda(\cF_a^+\otimes\cF_a^-)
 &=\sum_{z\in\Irr(\cD)}\nu_z\big([W:z]-kn[J(\one):z]\big)\\
 &=\nu_2(W)-2kn,
 \end{aligned}
\end{equation}
since $\nu_2(J(\one))=1+\nu_u=2$.

\smallskip
\noindent\emph{Terms outside $2G$.}
The full projection formula gives $I(g)\cong Y_g\otimes I(\one)$.
Every summand $z$ of $I(\one)$ has twist one, so
$\theta_{Y_g\otimes z}=\theta_{Y_g}\mu_g(z)$.
By adjunction the coefficient at $g$ in $\cF_a^\pm$ can therefore be evaluated using the same sum as in Lemma~\ref{lem:orth},
\[
 \begin{aligned}
 [\cF_a^\pm:g]&=\frac{\theta_{Y_g}^{\pm2}\mu_a(Y_g)}D
       \sum_z[I(\one):z]f_z\mu_{a\pm2g}(z)\\
   &=\theta_{Y_g}^{\pm2}\mu_a(Y_g)\delta_{a\pm2g,0}.
 \end{aligned}
\]
If $a\notin2G$, all pointed coefficients vanish.
Both factors are then scalar multiples of $[X]$ and their product is killed by $\lambda$.

\smallskip
\noindent\emph{Terms in $2G$.}
The first identity of \eqref{eq:indicators} at $j=2$ gives
\[
           \cF_0^+=\cF_0^-=\sum_{s\in T}[s]+\epsilon[X].
\]
Indeed the pointed category is $\Vect_G$ with positive spherical structure, so its second indicator is one on $T$ and zero elsewhere.
Conjugating the coefficients gives the negative power.
For $a=2b$, balancing gives $\theta_{Y_b\otimes i}^2=\theta_{Y_b}^2\theta_i^2\mu_{2b}(i)$.
Reindex by $Y_b\otimes i$ for the positive power and $Y_{-b}\otimes i$ for the negative power, using $\theta_{Y_{-b}}=\theta_{Y_b}$.
This gives
\[
 \cF_{2b}^+=\theta_{Y_b}^{-2}[-b]\otimes\cF_0^+,\qquad
 \cF_{2b}^-=\theta_{Y_b}^2[b]\otimes\cF_0^- .
\]
The scalars and invertible factors cancel in their product.
The square of the pointed sum contributes $\tau$ at the unit, the two cross terms give $2\tau\epsilon$ at $X$, and $\lambda$ kills the remaining term.
Thus each such $a$ contributes $2\tau\epsilon-kn\tau$.

Since $|2G|=n/\tau$, equation~\eqref{eq:weighted} becomes
\[
          \nu_2(W)-2kn=\frac{2\tau\epsilon-kn\tau}{\tau}=2\epsilon-kn .
\]
Subtracting $\nu_2(W)=\sum_z\kappa_z\nu_z$ from $[W:W]$ in \eqref{eq:mom} gives the second identity.
\end{proof}

\subsection{The case of multiplicity \texorpdfstring{$n$}{n}}
We now specialize to $k=1$.
Since $\epsilon=1$, Lemma~\ref{lem:moments} and Proposition~\ref{prop:avg} give
\[
            \nu_2(W)=n+2=[W:W].
\]
Equivalently, the sum in the second identity of \eqref{eq:defect} is zero.
Each summand is nonnegative, and $\kappa_z>0$ for every noninvertible $z$.
It follows that $\kappa_z=\nu_z=1$ for each such $z$.
All these objects are therefore self-dual.
The invertibles $Y_s$ with $s\in T$ are also self-dual.

\begin{prop}\label{prop:table}
The simples of $\cD$ are self-dual and have the following images.
In the third row choose one representative of each pair $\{g,-g\}$ outside $T$.
\nopagebreak
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Simple & Forgetful image & Number\\
\midrule
$Y_s$, $s\in T$ & $s$ & $\tau$\\
$u_s=Y_s\otimes u$, $s\in T$ & $s\oplus X$ & $\tau$\\
$a_{\{g,-g\}}\in A$ & $g\oplus(-g)\oplus X$ & $(n-\tau)/2$\\
$b\in B$ & $X$ & $(n+4-\tau)/2$\\
\bottomrule
\end{tabular}
\end{center}
Thus $W$ is the direct sum of all $n+2$ noninvertible simple representatives, and
\begin{equation}\label{eq:products}
 \begin{aligned}
 u^{\otimes 2}&\cong\one\oplus W,&
 u\otimes u_s&\cong Y_s\oplus W,&
 (u\otimes b)\oplus b&\cong W,\\
 u\otimes a&\cong W\oplus a,&
 a\otimes b&\cong W
 \end{aligned}
\end{equation}
for $a\in A$, $b\in B$ and $s\in T$.
\end{prop}
\begin{proof}
Lemma~\ref{lem:moments} identifies the pairs in the third row, and the last row follows from \eqref{eq:mom} since every $\kappa_b$ is one.
For $a=a_{\{g,-g\}}$ the first formula of \eqref{eq:common} gives
\[
 a\oplus(u\otimes a)\cong J(g)\oplus J(-g)\oplus W
                         \cong a^{\oplus 2}\oplus W .
\]
At $z=u_s$ it gives $u_s\oplus(u\otimes u_s)\cong Y_s\oplus u_s\oplus W$, and at $z=b$ the right side is $W$.
The second formula of \eqref{eq:common} gives $a\otimes b\cong W$.
\end{proof}

\subsection{Constancy at the boundary and proof of Theorem A}
In $u\otimes a$ with $a\in A$, the summand $a$ occurs twice.
To find the degrees of both copies we compare the column indexed by $a$ with a single multiplicity-free column indexed by an object in $B$.

\begin{prop}\label{prop:boundary}
If $\cC$ is pseudo-unitary of type $G+n$, then $N_u^{\cD}(t)=N_u^{\cD}(1)$.
\end{prop}
\begin{proof}
The tensor products $u^{\otimes 2},u\otimes u_s,u\otimes b,a\otimes b$ in \eqref{eq:products} are multiplicity-free, as are products with $Y_s$.
The corresponding graded products are fixed by Corollary~\ref{cor:parity}.
If $A$ is empty this already proves the assertion.
Otherwise fix $a\in A$ and choose one $b\in B$, possible since $|B|=(n+4-\tau)/2\geq2$.
Changing the cut by \eqref{eq:cut} gives
\[
       (u\star a,u\star b)_0=(u\star u,a\star b)_0
                   =(\one\oplus W,W)_0=n+2 .
\]
The fixed product $u\star b$ contains every noninvertible simple object except $b$, once.
All these objects are self-dual.
Lemma~\ref{lem:detect} thus fixes every noninvertible coefficient of $u\star a$ except possibly that of $b$.
Symmetry in \eqref{eq:matrices} gives $m_{ua}^b=m_{ub}^a=1$.
There are no invertible summands by \eqref{eq:products}, so this column is constant as well.
\end{proof}

\begin{proof}[Completion of Criterion~\ref{crit:finite} and proof of Theorem~\ref{thm:main}]
For $k=1$, Proposition~\ref{prop:boundary} gives \ref{it:matrix} for every pseudo-unitary category.
The equivalences proved in \S\ref{sub:tests} give all five conditions of Criterion~\ref{crit:finite}, including unitarizability.
Since unitarizability implies pseudo-unitarity, this settles $m=n$.
For $m<n$, Proposition~\ref{prop:small} gives unitarizability unconditionally.
\end{proof}

\section{The case of \texorpdfstring{$\bbZ/3\bbZ+6$}{Z/3Z + 6}}\label{sec:three}

To prove Theorem~\ref{thm:three}, assume that $\cC$ is pseudo-unitary of type $\bbZ/3\bbZ+6$.
Here $n=3$, $k=2$ and $d=3+2\sqrt3$.
Criterion~\ref{crit:finite} reduces the proof to the same matrix equality as in Proposition~\ref{prop:boundary}.
At $k=1$ we had equality of $\nu_2(W)$ and $[W:W]$.
Here $[W:W]=14$, whereas the average gives $\nu_2(W)=6+2\nu_2(X)$.
Two twist moments determine the sign of $\nu_2(X)$ and the total squared multiplicity at each remaining twist.
To determine duality and the individual multiplicities we then compare modular columns and use the indicator bound.
We keep the notation of \S\ref{sec:average}.

\subsection{Factorization and the twist of the pair object}
Corollary~\ref{cor:secondpower} gives $r\mid4$, while $r=[G:K]$ divides $3$.
Thus $K=G$, and the results of \S\S\ref{sub:ind}--\ref{sub:average} apply.
Since $T=\{0\}$, the bicharacter $(a,f)\mapsto\mu_a(Y_f)$ of Lemma~\ref{lem:orth} is nondegenerate.
For any simple object of the center there is a unique lift whose character cancels its monodromy character.
Hence each simple object has a unique expression up to isomorphism as $Y_f\otimes z$ with $z\in\Irr(\cD)$.
Since the two factors centralize one another, the tensor product functor
\[
                \cP\boxtimes\cD\longrightarrow\cZ(\cC),\qquad
                Y_f\boxtimes z\longmapsto Y_f\otimes z
\]
is a braided equivalence \cite[Cor.~3.15]{2611.11240}.
In particular $\cD$ is modular and $\FPdim(\cD)=D^2/3=16d^2$.

Choose a generator $g$ of $G$ and write $\omega=e^{2\pi i/3}$.
The nondegenerate quadratic form on the pointed part has
$\theta_{Y_{\ell g}}=\omega^{\ell^2}$ for $\ell\in\bbZ/3\bbZ$, after complex conjugation of the modular data if necessary.
Indeed $\theta_{Y_g}=\theta_{Y_{-g}}$ and the nontrivial bicharacter value at $(g,g)$ is $\theta_{Y_g}^{-1}$.
The indicator values used below are real, so we can use either choice consistently.

The only elements outside $T$ are $g,-g$.
By Lemma~\ref{lem:moments}, $a=J(g)\cong J(-g)$ is the unique member of $A$.
It is self-dual and $\theta_a=\theta_{Y_g}^{-1}=\omega^{-1}$.
This derives the following table, in agreement with \cite[Prop.~4.2 and Fig.~1]{2611.11240}.
Put $\eta_b=\theta_b$ for $b\in B$.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Simple & Forgetful image & Dimension & Twist\\
\midrule
$\one$ & $\one$ & $1$ & $1$\\
$u$ & $\one\oplus X^{\oplus 2}$ & $h=1+2d$ & $1$\\
$a$ & $g\oplus(-g)\oplus X^{\oplus 2}$ & $\alpha=2+2d$ & $\omega^{-1}$\\
$b\in B$ & $X^{\oplus \kappa_b}$ & $\kappa_bd$ & $\eta_b$\\
\bottomrule
\end{tabular}
\end{center}
By \eqref{eq:mom} and \eqref{eq:defect},
\begin{equation}\label{eq:Wthree}
 \begin{aligned}
 W&\cong u^{\oplus 2}\oplus a^{\oplus 2}\oplus\bigoplus_{b\in B} b^{\oplus\kappa_b},
 &\sum_{b\in B}\kappa_b^2&=6,\\
 2\nu_u+2\nu_a+\sum_{b\in B}\kappa_b\nu_b&=6+2\epsilon,& [W:W]&=14.
 \end{aligned}
\end{equation}
In \eqref{eq:common}, taking $z=a$ gives the product with $u$.
For the tensor square of $a$, the projection formula gives
\[
  J(g)\otimes a\cong J(g\otimes U(a))
     \cong J(-g)\oplus J(\one)\oplus W^{\oplus 2}.
\]
Together these give
\begin{equation}\label{eq:stretch}
 \begin{gathered}
 u^{\otimes 2}\cong\one\oplus W^{\oplus 2},\qquad
 u\otimes a\cong a\oplus W^{\oplus 2},\qquad
 a^{\otimes 2}\cong\one\oplus u\oplus a\oplus W^{\oplus 2},\\
 (u\otimes b)\oplus b\cong W^{\oplus \kappa_b},\qquad a\otimes b\cong W^{\oplus \kappa_b}.
 \end{gathered}
\end{equation}

\subsection{Two twist moments}
Larson uses the first two twist traces on $I(X)$ to bound the multiplicity for $\bbZ/3\bbZ$ \cite[\S4.3]{MR3229513}.
For the products and moments compare \cite[Prop.~4.7, Thm.~4.12 and Cor.~4.13]{2611.11240}.
Example~4.16 there records the six twists and both moments in the known realization.
Here we separate the pointed factor and derive the required data for the given pseudo-unitary category.
The multiplicity of $X$ in $U(Y_{\ell g}\otimes z)$ is $\kappa_z$.
The twist of this simple object is $\omega^{\ell^2}\theta_z$ because the two factors centralize each other.
Consequently the first formula of \eqref{eq:indicators} splits into two sums,
\[
 \begin{aligned}
 D\nu_j(X)
   &=\left(\sum_{\ell=0}^2\omega^{j\ell^2}\right)
                \sum_{z\in\Irr(\cD)}\kappa_z f_z\theta_z^j\\
   &=(1+2\omega^j)
       \left(2h+2\alpha\omega^{-j}+d\sum_{b\in B}\kappa_b^2\eta_b^j\right).
 \end{aligned}
\]
For $j=1$ the left side vanishes since $\nu_1(X)=[X:\one]=0$.
For $j=2$ it is $D\epsilon$.
Using $1+2\omega=i\sqrt3$, $1+2\omega^2=-i\sqrt3$ and $D/d=4\sqrt3$ gives
\begin{equation}\label{eq:momthree}
   \sum_b\kappa_b^2\eta_b=-2+4i,\qquad
   \sum_b\kappa_b^2\eta_b^2=-2+4i(\epsilon-1).
\end{equation}
If $\epsilon=-1$, the second moment would be $-2-8i$, of modulus greater than $\sum_b\kappa_b^2=6$.
Thus $\epsilon=1$ and $\nu_2(W)=8$.

Write $\eta_b=x_b+iy_b$.
The imaginary part of the second moment gives $\sum_b\kappa_b^2 x_by_b=0$.
The first moment gives $\sum_b\kappa_b^2(x_b-y_b)=-6$.
Using $x_b^2+y_b^2=1$ we obtain
\[
           \sum_b\kappa_b^2(x_b-y_b+1)^2=2\cdot6-2\cdot6=0 .
\]
Thus every $\eta_b$ lies on the intersection of the line $y=x+1$ with the unit circle.
Put $B_\xi=\{b\in B:\eta_b=\xi\}$.
The only possible twists are $-1,i$, and the first moment gives
\[
   \sum_{b\in B_{-1}}\kappa_b^2=2,\qquad
   \sum_{b\in B_{\mathrm i}}\kappa_b^2=4 .
\]
It follows that $B_{-1}=\{p,q\}$ with $\kappa_p=\kappa_q=1$.
The second equality still allows one object of multiplicity two.

\subsection{Balancing and the two columns}\label{sub:balancing}
For $b,c\in B$ define
\[
 M_{bc}=\kappa_b\kappa_c,\qquad \delta_{c,\overline{b}}=[c:\overline{b}],
 \qquad n_\xi(b,c)=\sum_{z\in B_\xi}\kappa_z[b\otimes c:z] .
\]
Thus $\delta_{c,\overline{b}}$ is one if $c\cong\overline{b}$ and zero otherwise.
In the next computation abbreviate $M_{bc},\delta_{c,\overline{b}}$ to $M,\delta$.
By reciprocity and \eqref{eq:stretch} we have
$[b\otimes c:u]=[u\otimes\overline{b}:c]=M-\delta$ and $[b\otimes c:a]=M$.
Taking dimensions gives
\begin{equation}\label{eq:count}
 \begin{gathered}
 b\otimes c\cong\one^{\oplus\delta}\oplus u^{\oplus(M-\delta)}
 \oplus a^{\oplus M}\oplus\bigoplus_{z\in B}z^{\oplus[b\otimes c:z]},\\
 n_{-1}(b,c)+n_{\mathrm i}(b,c)=2M+2\delta .
 \end{gathered}
\end{equation}
Indeed the remaining dimension is $Md^2-\delta-(M-\delta)h-M\alpha=d(2M+2\delta)$.
Applying \eqref{eq:balancing} in $\cD$ before simplifying gives
\[
 \eta_b\eta_c S^{\cD}_{bc}
     =\delta+(M-\delta)h+M\alpha\omega^{-1}
           +d\big(-n_{-1}(b,c)+i n_{\mathrm i}(b,c)\big).
\]
Substitute $h=1+2d$ and $\alpha\omega^{-1}=-(1+d)-2di$ to obtain
\begin{equation}\label{eq:balance}
 \eta_b\eta_c\,\frac{S^{\cD}_{bc}}d
     =M-2\delta-n_{-1}(b,c)+i\big(n_{\mathrm i}(b,c)-2M\big).
\end{equation}
If at least one of $b,c$ is self-dual then $S^{\cD}_{bc}$ is real, since dualizing an index conjugates the entry.
Under this hypothesis equal twists force $n_{\mathrm i}(b,c)=2M$.
Unequal twists give $\delta=0$ and the left side is purely imaginary, so $n_{-1}(b,c)=n_{\mathrm i}(b,c)=M$.

We record the consequence of \eqref{eq:columns} used twice below.
If the difference of the modular columns at $p,q$ is a nonzero multiple of $e_p-e_q$, and the eigenvalues for multiplication by $x$ on their conjugates are both $\lambda$, then
\begin{equation}\label{eq:difference}
       [x\otimes p:p]-[x\otimes q:p]=\lambda .
\end{equation}
Indeed the conjugate difference spans the same line, and we take its $p$ coordinate after multiplication.

\begin{lem}\label{lem:exceptional}
One has $q\cong\overline{p}$.
The set $B_{\mathrm i}$ consists of four self-dual simple objects $x$ with $\kappa_x=1$.
Moreover
\[
       p\otimes q\cong\one\oplus a\oplus\bigoplus_{x\in B_{\mathrm i}}x ,
\]
and $x\otimes p$ and $x\otimes q$ are multiplicity-free for every $x\in B_{\mathrm i}$.
\end{lem}
\begin{proof}
Duality preserves twist.
If $p$ and $q$ were both self-dual, \eqref{eq:count} and \eqref{eq:balance} would give
\[
 S^{\cD}_{pp}=S^{\cD}_{qq}=-3d,\qquad S^{\cD}_{pq}=d,\qquad
 S^{\cD}_{px}=S^{\cD}_{qx}=\kappa_xd\quad(x\in B_{\mathrm i}).
\]
The entries at $\one,u,a$ agree on the two columns by \eqref{eq:stretch} and balancing.
Thus the column difference would be $-4d(e_p-e_q)$.
Equation~\eqref{eq:difference} with $\lambda=\kappa_x$ gives
\[
              [p^{\otimes 2}:\overline{x}]=[x\otimes p:p]\geq\kappa_x .
\]
Since $B_{\mathrm i}$ is closed under duality and $\kappa_{\overline{x}}=\kappa_x$, this would force
$n_{\mathrm i}(p,p)\geq\sum_{x\in B_{\mathrm i}}\kappa_x^2=4$, contradicting $n_{\mathrm i}(p,p)=2$.

Hence $q\cong\overline{p}$ and both second indicators vanish.
Using \eqref{eq:Wthree} gives
\[
 8=2\nu_u+2\nu_a+\sum_{x\in B_{\mathrm i}}\kappa_x\nu_x
      \leq4+\sum_{x\in B_{\mathrm i}}\kappa_x
      \leq4+\sum_{x\in B_{\mathrm i}}\kappa_x^2=8 .
\]
Equality forces $\kappa_x=\nu_x=1$ for every $x\in B_{\mathrm i}$, so there are four of them.

All rows outside $\{p,q\}$ now agree on the two columns by self-duality.
Their difference is nonzero by invertibility of $S^{\cD}$ and is a multiple of $e_p-e_q$ by symmetry and duality.
For $x\in B_{\mathrm i}$ the unequal-twist calculation gives
$n_{-1}(x,p)=n_{\mathrm i}(x,p)=1$ and $S^{\cD}_{xp}=S^{\cD}_{xq}=d$.
Together with \eqref{eq:count} this proves multiplicity-freeness of $x\otimes p$ and its dual.
Using \eqref{eq:difference} this time with $\lambda=1$ gives $[x\otimes p:p]\geq1$.
By reciprocity $[p\otimes q:x]=[x\otimes p:p]$.
The four contributions exhaust the count $n_{-1}(p,q)+n_{\mathrm i}(p,q)=4$.
\end{proof}

\subsection{One coefficient of associativity}
\begin{proof}[Proof of Theorem~\ref{thm:three}]
It suffices to prove that the graded fusion matrix of $u$ is constant.
We first determine the products on $B\times B$.
By Lemma~\ref{lem:exceptional} and Corollary~\ref{cor:parity}, $p\star q$, $x\star p$ and $x\star q$ are fixed for $x\in B_{\mathrm i}$.
Changing the cut gives
\[
              (x\star x,p\star q)_0=(x\star p,x\star q)_0 .
\]
The right side is constant.
Lemma~\ref{lem:detect} therefore fixes the coefficients of $x\star x$ at $\one,a$ and all members of $B_{\mathrm i}$.
The coefficient at $u$ is zero by \eqref{eq:count}, since $M=\delta=1$.
The remaining coefficients at $p,q$ equal $m_{xq}^x,m_{xp}^x$ respectively by permutation of the three objects.
It follows that $b\star\overline{b}$ is fixed for every $b\in B$.
Lemma~\ref{lem:cut} now fixes every graded product on $B\times B$.

We use these products to determine $u\star e$ for $e\in B$.
In this proof set $\Delta(y,z)=y\star z-y\otimes z$ on formal classes.
For $b,c\in B$, the summands of $b\otimes c$ outside $B$ form
$\one^{\oplus\delta_{c,\overline{b}}}\oplus u^{\oplus(1-\delta_{c,\overline{b}})}\oplus a$.
Compare $(b\star c)\star e=b\star(c\star e)$ with ordinary associativity for $b,c,e\in B$.
All terms through $B$ agree with the corresponding ordinary terms, and multiplication by the unit is fixed.
Subtracting gives
\[
  \Delta(a,e)+(1-\delta_{c,\overline{b}})\Delta(u,e)
       =\Delta(a,b)+(1-\delta_{c,\overline{e}})\Delta(u,b).
\]
Fix $b\ne e$ and compare $c=\overline{b}$ with $c$ distinct from both $\overline{b},\overline{e}$.
Only the coefficient of $\Delta(u,e)$ changes.
Thus $\Delta(u,e)=0$ for every $e$, and $\Delta(a,e)$ is independent of $e$.

For $x\in B$, permutation gives $m_{ae}^x=m_{e\overline{x}}^{\overline{a}}$, constant by fixedness on $B\times B$.
Likewise $m_{ae}^u=m_{eu}^{\overline{a}}$ is constant, and the unit coefficient vanishes.
Since $a\otimes e\cong W$ by \eqref{eq:stretch}, the only possible change is at $a$ itself.
In the Grothendieck group with Laurent polynomial coefficients we obtain
\[
         a\star e=[W]+\sigma(t)a,\qquad
         \sigma(t)=m_{ae}^a(t)-2,\qquad \sigma(1)=0 .
\]
The same polynomial works for all $e\in B$.

Take the coefficient of $a$ in $(p\star q)\star a=p\star(q\star a)$.
The left side contributes $1+m_{aa}^a(t)+4(2+\sigma(t))$ by Lemma~\ref{lem:exceptional}.
The transpose identity in \eqref{eq:matrices} and $\overline{p}\cong q$ give
\[
  [p\star(q\star a):a]
     =\sum_z m_{pz}^a(t)m_{qa}^z(t)=\sum_z m_{qa}^z(t)^2 .
\]
The ordinary column has squared length $[W:W]=14$ and $a$ coefficient two.
Thus
\[
    1+m_{aa}^a(t)+4(2+\sigma)=14+4\sigma+\sigma^2,
    \qquad m_{aa}^a(t)=5+\sigma^2 .
\]
All nonconstant coefficients of $\sigma$ are nonnegative.
If $\sigma\ne0$, then $[t^0]\sigma<0$ since $\sigma(1)=0$.
It follows that
\[
  [t^0]m_{aa}^a(t)=5+[t^0]\sigma^2
           \geq5+\big([t^0]\sigma\big)^2>5=m_{aa}^a(1),
\]
contradicting nonnegativity of the coefficients of $m_{aa}^a$.

Therefore $\sigma=0$ and every product with $p$ is fixed.
Thus $N_p^{\cD}(t)$ is constant.
Since $p\ncong\overline{p}$, \eqref{eq:count} gives $[p^{\otimes 2}:u]=1$.
Applying \eqref{eq:propagate} to $p$ with $j=2$ gives $N_u^{\cD}(t)=N_u^{\cD}(1)$.
By Criterion~\ref{crit:finite}, condition~\ref{it:matrix} implies that $\cC$ is unitarizable.
Conversely, every unitarizable fusion category is pseudo-unitary.
\end{proof}

\begin{rem}[The remaining fusion coefficients]\label{rem:fulltable}
We record the full table separately from the proof to compare it with the known realization.
For that realization Edie-Michell \cite[Thm.~5.2]{MR4589524} identifies the center as a product of a pointed category and a category of local modules.
Compare the fusion rules of Yu \cite[Props.~3.2--3.3, Lem.~3.4 and Thm.~3.6]{2312.12195}.
In Yu's notation $u$ corresponds to $Y_5$, $a$ to $Y_4$, the pair $\{p,q\}$ to $\{Y_2,Y_3\}$ and $B_{\mathrm i}$ to $\{Y_1,X_1,X_2,X_3\}$.
We derive the table from the preceding calculations for the given category.
For $x,y\in B_{\mathrm i}$, $x\ne y$, one has
\begin{equation}\label{eq:six}
 \begin{aligned}
   x\otimes y&\cong u\oplus a\oplus\bigoplus_{z\in B_{\mathrm i}\setminus\{x,y\}}z,&
   x^{\otimes 2}&\cong\one\oplus a\oplus p\oplus q\oplus x^{\oplus 2},\\
   x\otimes p&\cong u\oplus a\oplus p\oplus x,&
   p^{\otimes 2}&\cong u\oplus a\oplus q^{\oplus 2},\\
   p\otimes q&\cong\one\oplus a\oplus\bigoplus_{z\in B_{\mathrm i}}z ,
 \end{aligned}
\end{equation}
together with the dual identities.
For distinct $x,y\in B_{\mathrm i}$ we have $S^{\cD}_{xx}=3d$ and $S^{\cD}_{xy}=-d$.
Using \eqref{eq:columns} as above, the column difference is $4d(e_x-e_y)$.
Tensoring with $p$ fixes this difference, giving $[p\otimes x:x]\ge1$ and exhausting the single output in $B_{\mathrm i}$.
For $z\in B_{\mathrm i}\setminus\{x,y\}$ tensoring with $z$ negates the difference.
Thus $[z\otimes x:y]=[z\otimes y:y]+1\ge1$.
Varying $y$ exhausts both exceptional outputs of $z\otimes x$.
By reciprocity $x^{\otimes 2}$ contains $p,q$ and no other member of $B_{\mathrm i}$ than $x$.
Finally $p^{\otimes 2}$ contains no member of $B_{\mathrm i}$ since $[x\otimes p:q]=0$, and $[p^{\otimes 2}:p]=[p\otimes q:p]=0$.
The weighted counts give \eqref{eq:six}.

For the size of the six-strand test in \S\ref{sub:main}, substitute the multiplicities from Lemma~\ref{lem:exceptional} into \eqref{eq:stretch}.
Tensoring $u^{\otimes 2}\cong\one\oplus W^{\oplus 2}$ with $u$ gives
\[
     u^{\otimes 3}\cong \one^{\oplus 4}\oplus u^{\oplus 57}\oplus a^{\oplus 60}
                 \oplus\bigoplus_{b\in B} b^{\oplus 26}.
\]
By self-duality of $u$, $\dim_{\bbC}V_6=[u^{\otimes 3}:u^{\otimes 3}]=10{,}921$.
\end{rem}

\section{Finite quantum dilogarithms and the Stark connection}\label{sec:arithmetic}

\subsection{The finite equation and its normalization}
We start afresh with a finite abelian group $G$ of order $N>1$ and a quadratic form $Q:G\to\bbC^\times$.
Its associated bicharacter
\[
                    B_Q(x,y)=\frac{Q(x+y)}{Q(x)Q(y)}
\]
is assumed nondegenerate.
Initially let $s=\sqrt N>0$.
A finite quantum dilogarithm is a function $E:G\to\bbC$ satisfying, for a common constant $C\ne0$ and every $x,y\in G$,
\begin{equation}\label{eq:finite}
 B_Q(x,y)E(x)E(y)=C+\frac1s\sum_{z\in G}E(y-z)E(z)Q(z)E(x-z).
\end{equation}
We use the normalization of Radchenko and Wheeler \cite[Def.~4, (31), Thm.~5 and Rem.~3]{2609.21892}.
In particular we impose the relation at zero even in the small orders $2\leq N\leq4$.
The identities needed below are
\begin{equation}\label{eq:reflection}
       E(0)^2=sE(0)+1,\qquad E(g)E(-g)=Q(g)^{-1}\quad(g\ne0).
\end{equation}
In applying the construction under a field embedding we transport all the presentation parameters at once, including the chosen roots.
We keep the letters $E,Q,B_Q,s$ for their images.
In particular the transported $s$ is real, but can have either sign.

The construction in \cite[\S\S5.4--5.5, Thm.~12]{2609.21892} gives a category $\cC_E$ of type $G+N$.
Its simple objects $\alpha_g$ and $\rho$ take the roles of $g$ and $X$ in \eqref{eq:rules}.
Its dimension parameter is $d_E=-s/E(0)$.
The point of retaining the presentation is that $E(g)$ is a coordinate in a multiplicity space.
A tensor equivalence with a unitary model initially gives no reason for the chosen coordinates to be orthonormal.

\subsection{Inclusions, projections and the Hermitian form}
For $g,j\in G$ the prescribed inclusions and projections in
$\rho^{\otimes 2}\cong\bigoplus_g\alpha_g\oplus\rho^{\oplus N}$ are
\[
 \begin{aligned}
 S_g&:\alpha_g\to\rho^{\otimes 2},& S'_g&:\rho^{\otimes 2}\to\alpha_g,\\
 T_j&:\rho\to\rho^{\otimes 2},& T'_j&:\rho^{\otimes 2}\to\rho .
 \end{aligned}
\]
Here $\alpha_0=\one$.
The primes denote projections dual to the inclusions for composition,
\[
 \begin{gathered}
 S'_gS_g=\id_{\alpha_g},\qquad S'_gS_h=0\ (g\ne h),\qquad
 T'_jT_l=\delta_{jl}\id_\rho,\qquad S'_gT_j=T'_jS_g=0,\\
      \sum_g S_gS'_g+\sum_j T_jT'_j=\id_{\rho^{\otimes 2}} .
 \end{gathered}
\]
On both sides the coevaluation and evaluation for $\rho$ are $S_0$ and $d_ES'_0$.
We reserve $*$ for the Hilbert adjoint in a unitary model.

We need two actions on the multiplicity space $\cC_E(\rho\to\rho^{\otimes 2})$.
Take the isomorphisms $a_g:\alpha_g\otimes\rho\to\rho$ and $v_g:\rho\to\rho\otimes\alpha_g$ of \cite[(44)--(47) and \S5.5]{2609.21892}.
Normalize $v_g$ so that $(\id_\rho\otimes a_g)(v_g\otimes\id_\rho)S_0=S_0$.
We use the canonical associators in the following composites.
For $T:\rho\to\rho^{\otimes 2}$ the first action is
\[
       T\longmapsto(a_g\otimes\id_\rho)(\id_{\alpha_g}\otimes T)a_g^{-1}.
\]
In the strict endomorphism model $\alpha_g\circ\rho=\rho$ and this action is $T\mapsto\alpha_g(T)$.
On the chosen basis it sends $T_j$ to $B_Q(g,j)^{-1}T_j$ by \cite[(46) and the following display]{2609.21892}.

For the second action put $P_g=(\id_\rho\otimes a_g)(v_g\otimes\id_\rho)$.
In our tensor notation \cite[(46)--(47), \S5.5]{2609.21892} gives
\[
          P_g=\sum_{h\in G} B_Q(g,h)^{-1}S_hS'_h
                         +\sum_{h\in G}T_{h-g}T'_h .
\]
Composing with $S_0$ kills the second sum and leaves $S_0$, since $B_Q(g,0)=1$.
Composing with $T_j$ kills the first sum and leaves only the term $h=j$ in the second.
Thus $P_g$ fixes the unit summand and the action $T\mapsto P_gT$ sends $T_j$ to $T_{j-g}$.

\begin{lem}[Adjoints in the given presentation]\label{lem:phase}
If $\cC_E$ is unitarizable, then
\[
                \overline{E(g)}=Q(g)E(-g)\qquad(g\in G).
\]
\end{lem}
\begin{proof}
Transport the intertwiners to a unitary model using the tensorators of the equivalence.
We first show that the Gram matrix of the $T_j$ for any such transport is scalar.
On the space of maps $\rho\to\rho^{\otimes 2}$ the Hilbert inner product is given by $v^*w=\ip{v}{w}\id_\rho$.

Each isomorphism between simple objects is a scalar multiple of a unitary, so each operation scales the norm by a common positive factor.
Its finite order forces that factor to be one.
By nondegeneracy, for $j\ne l$ some $g$ gives different eigenvalues on $T_j,T_l$.
The first operation then forces orthogonality.
The translations in the second operation force equal norms.
Hence for a common $c>0$,
\[
             T_j^*T_l=c\delta_{jl}\id_\rho,\qquad T'_j=c^{-1}T_j^* .
\]
The second identity follows by evaluating both sides on every $T_l$ and $S_h$.

We now compute in the original coordinates.
The endomorphism notation $\rho(f)$ of \cite[p.~26]{2609.21892} means $\id_\rho\otimes f$.
The two projections we need are
\begin{equation}\label{eq:adjoints}
 \begin{aligned}
 s(T'_0\otimes\id_\rho)(\id_\rho\otimes T_g)T_0
       &= E(g)T_0,\\
 sT'_0(\id_\rho\otimes T'_g)(T_0\otimes\id_\rho)
       &= Q(g)E(-g)T'_0 .
 \end{aligned}
\end{equation}
For clarity, expand $s(\id_\rho\otimes T_g)$ and $s(\id_\rho\otimes T'_g)$ using the two formulas there.
Terms involving the invertible summands are killed by $T'_0 S_h=0$ or $S'_hT_0=0$, with the corresponding identity factor when needed.
The surviving candidate terms indexed by $h,k\in G$ in the two expansions are respectively
\[
 \begin{aligned}
 &Q(h)E(h+g)B_Q(g,k)^{-1}
                (T_{h+k}\otimes\id_\rho)T_{-h}T'_k,\\
 &Q(g+h)Q(h)^{-1}E(-h-g)B_Q(g,k)
                T_kT'_{-h}(T'_{h+k}\otimes\id_\rho).
 \end{aligned}
\]
In the first line $T'_k T_0$ requires $k=0$ and $T'_0T_{h+k}$ requires $h+k=0$.
In the second line $T'_0T_k$ and $T'_{h+k}T_0$ impose exactly the same two conditions.
Thus only $h=k=0$ remains, giving \eqref{eq:adjoints}.

Take the Hilbert adjoint of the first equation in \eqref{eq:adjoints}.
Since $s$ is real, substituting $T_j^*=cT'_j$ and $(T'_j)^*=c^{-1}T_j$ gives
\[
           c\,sT'_0(\id_\rho\otimes T'_g)(T_0\otimes\id_\rho)
                 =c\,\overline{E(g)}T'_0 .
\]
Cancel $c$ and compare with the second equation in \eqref{eq:adjoints}.
Since $T'_0\ne0$, we obtain $\overline{E(g)}=Q(g)E(-g)$ in the original basis.
\end{proof}

\subsection{The positive root}
\begin{prop}\label{prop:RW}
Put $d_E=-s/E(0)$.
If $d_E>0$, $\cC_E$ is unitarizable and $|E(g)|=1$ for every $g\ne0$.
\end{prop}
\begin{proof}
The left and right dimension scalars from the specified duality maps both equal $d_E$, since $S'_0S_0=\id_{\one}$.
Thus $|\rho|^2=d_E^2$.
By \eqref{eq:reflection},
\[
             d_E=E(0)^{-2}-1,\qquad d_E^2=N(1+d_E).
\]
The positive root is $\FPdim(\rho)$.
The global dimension $N+d_E^2$ then gives pseudo-unitarity.
Here $m=n=N$, so Theorem~\ref{thm:main} gives a unitary model of $\cC_E$.
For $g\ne0$, Lemma~\ref{lem:phase} gives $|E(g)|^2=Q(g)E(g)E(-g)=1$.
\end{proof}

\begin{rem*}[Hermiticity in the SIC presentation]
In the study of symmetric informationally complete (SIC) measurements, \cite[Lems.~VI.50--VI.51]{2611.01524} considers the finite quantum dilogarithm $E_*$.
Let $E=\sigma(E_*)$ be a conjugate for which transporting all parameters gives normalized data as above with $d_E>0$.
In the notation of that presentation put $a(g)=Q(g)$ and $b(g)=E(g)/s$.
Since $s$ is real, Lemma~\ref{lem:phase} gives
\[
                  \overline{b(g)}=a(g)b(-g)\qquad(g\in G),
\]
which is condition \textup{(I7)}.
This gives the Hermiticity conclusion of \cite[Conj.~VI.55]{2611.01524} for the pseudo-unitary conjugates covered by this identification.
The separate assertion about real type at other embeddings remains open here.
\end{rem*}

\subsection{The arithmetic family}\label{sub:arithfamily}
We now relate the cyclic values in \eqref{eq:arithmeticdata} to the general construction.
Use row vectors and let $I_2$ denote the two by two identity matrix.
For $\gamma=\left(\begin{smallmatrix}a&b\\c&d'\end{smallmatrix}\right)\in\SL_2(\bbZ)$ with $c>0$ and trace $N+2>2$, set
\[
 \Gamma_\gamma=\bbZ^2/\bbZ^2(I_2-\gamma),\qquad
 \varepsilon_N=\frac{N+2+\sqrt{N(N+4)}}2 .
\]
Choose the real fixed point $\tau_\gamma$ of $\gamma$ with $c\tau_\gamma+d'=\varepsilon_N$.
Write $F_\gamma^+$ for the arithmetic function of Radchenko and Wheeler \cite[(1)--(4), Prop.~10]{2609.21892} on this quotient, with $F_\gamma^+(0)=\sqrt{\varepsilon_N}$.
For a nonzero class of a row $v=(v_1,v_2)$ their convention is
\[
 F_\gamma^+([v])=\mu_\gamma
    \Phi_{\gamma,v_1,0}\left(\frac{v_1\tau_\gamma+v_2}{\varepsilon_N^{-1}-1}
                         \,\middle|\,\tau_\gamma\right).
\]
Here $\mu_\gamma=\eta(\gamma z)/(\eta(z)\sqrt{cz+d'})$ is the Dedekind eta multiplier for $z$ in the upper half-plane.
The function $\Phi$ is the continued modular quantum dilogarithm in their equation (1), with the second argument displayed after a vertical bar.

For $\gamma_n$ the chosen fixed point is $\varepsilon_n$.
By \cite[Props.~6.4--6.5]{2610.11652} we have
\begin{equation}\label{eq:cyclicident}
            E_n(j)=F_{\gamma_n}^+([(0,-j)])\qquad (0\leq j<n).
\end{equation}
Indeed the argument for $j\ne0$ is $-j/(\varepsilon_n^{-1}-1)=j/(1-\varepsilon_n^{-1})$.
At zero both sides are $\sqrt{\varepsilon_n}$.

For $\gamma$ of trace $N+2$ and a row $v=(v_1,v_2)$ the quadratic form of \cite[(3), Thm.~2 and Prop.~10]{2609.21892} is
\[
 Q_\gamma([v])=(-1)^{v_1+v_2+v_1v_2}
              \exp\!\left(\frac{\pi i}{N}\det\begin{pmatrix}v\gamma\\v\end{pmatrix}\right).
\]
The arithmetic data $E=F_\gamma^+$ satisfy the normalized finite equations for $N>1$.
In particular $E(0)^2=\varepsilon_N$.
The values are algebraic by \cite[Thm.~8]{2609.21892}.
Write $K_\gamma=\bbQ\big(F_\gamma^+(v)\mid v\in\Gamma_\gamma\big)$.

\begin{cor}\label{cor:unitcircle}
For every arithmetic datum above with $N>1$ and every embedding $\iota:K_\gamma\hookrightarrow\bbC$ sending $\varepsilon_N$ to $\varepsilon_N^{-1}$, one has
\[
                 |\iota(F_\gamma^+(v))|=1\qquad (0\ne v\in\Gamma_\gamma).
\]
The corresponding transported categories are unitarizable.
In particular these constructions give unitary realizations of type $G+|G|$ for each nontrivial product of two finite cyclic groups.
\end{cor}
\begin{proof}
Extend $\iota$ once to the field containing all presentation parameters.
By \eqref{eq:reflection} the transported parameter $d_E=E(0)^{-2}-1$ is $\varepsilon_N-1>0$.
Proposition~\ref{prop:RW} applies simultaneously to every argument.
In particular complex conjugation in Lemma~\ref{lem:phase} is taken after transport.
No compatibility of the embedding with conjugation is needed.

For $a,b\geq1$ with $a\mid b$ and $ab>1$ use the construction in \cite[Cor.~3]{2609.21892} with
\[
       \gamma=\begin{pmatrix}ab+1&a\\b&1\end{pmatrix},\qquad
       I_2-\gamma=\begin{pmatrix}-ab&-a\\-b&0\end{pmatrix}.
\]
The entries of $I_2-\gamma$ have greatest common divisor $a$ and its determinant is $-ab$.
Its Smith factors are $a,b$, giving $\Gamma_\gamma\cong\bbZ/a\bbZ\times\bbZ/b\bbZ$.
The expanding eigenvalue is a real quadratic unit, since $(N+1)^2<N(N+4)<(N+2)^2$ for $N>1$.
The conjugation of its quadratic field extends to $K_\gamma$.
This supplies the required embedding, and every product of two cyclic groups has such invariant factors.
\end{proof}

For $N=1$ there are no nonzero arguments, and Theorem~\ref{thm:main} covers the Fibonacci category.

\subsection{The cyclic specialization}
\begin{proof}[Proof of Corollary~\ref{cor:cyclic}]
The rows $(-n-1,1)$ and $(-1,1)$ of $I_2-\gamma_n$ identify the two standard basis classes and impose order $n$ on their common class.
Thus $[(0,-j)]$, $0\leq j<n$, exhaust $\Gamma_{\gamma_n}$ without repetition.
By \eqref{eq:cyclicident} and \eqref{eq:arithmeticdata}, $K_{\gamma_n}\subseteq L_n$.
Since $\iota$ inverts $\varepsilon_n$, Corollary~\ref{cor:unitcircle} applied to its restriction gives the result.
\end{proof}

\begin{ex}[The phase in cyclic coordinates]
For $v_j=(0,-j)$ we have $v_j\gamma_n=(-j,0)$ and hence $\det\left(\begin{smallmatrix}v_j\gamma_n\\v_j\end{smallmatrix}\right)=j^2$.
Thus
\[
 q_n(j):=Q_{\gamma_n}([v_j])=(-1)^j\exp(\pi i j^2/n),\qquad
 B_{Q_{\gamma_n}}([v_j],[v_l])=\zeta_n^{jl}.
\]
Indeed the two factors in $q_n(j)$ both change by $(-1)^n$ on replacing $j$ by $j+n$.
Taking the quotient $q_n(j+l)/(q_n(j)q_n(l))$ gives the second formula.

For $1\leq j<n$, \eqref{eq:reflection} gives
\[
                      E_n(j)E_n(n-j)=q_n(j)^{-1}.
\]
For distinct arguments this fixes only the product of the moduli, since $q_n(j)$ is a root of unity in $L_n$.
For $\iota$ as in Corollary~\ref{cor:cyclic} the transported dimension parameter is $\iota(E_n(0))^{-2}-1=\varepsilon_n-1>0$.
In the transported category Lemma~\ref{lem:phase} gives
\[
 \overline{\iota(E_n(j))}=\iota(q_n(j))\iota(E_n(n-j)).
\]
Multiplying by $\iota(E_n(j))$ and using reflection gives the individual absolute value.

For example, $q_3(1)=q_3(2)=\zeta_3^2$, so $E_3(1)E_3(2)=\zeta_3$.
At each embedding sending $\sqrt{21}$ to $-\sqrt{21}$, the two images have absolute value one even if $\iota$ also conjugates $\zeta_3$.
Here the multiplicity is $3$.
Theorem~\ref{thm:three} treats the same group with multiplicity $6$.
\end{ex}

\begin{rem}[Scope of the arithmetic conclusion]
Up to roots of unity and inversion, He, Liu, Lu, Palcoux and Ren identify the cyclic values with Shintani--Faddeev real-multiplication values.
After \cite[Conj.~6.8]{2610.11652} they explain how the Artin action predicted by the order-one abelian Stark conjecture implies the modulus assertion.
For this family see also the reciprocity argument in \cite[\S9.2, Prop.~7]{StarkReciprocity2026}.
Our proof uses categorical adjoints and the finite equations.
The predicted ray class field and reciprocity law remain outside its scope.
\end{rem}

\begingroup
\raggedright
\newcommand{\etalchar}[1]{$^{#1}$}

\endgroup
\end{document}